\documentclass[11pt,reqno]{amsart}

\usepackage[a4paper,margin=1.1in]{geometry}

\usepackage[T1]{fontenc}
\usepackage{amssymb}

\usepackage{newtxtext,newtxmath}
\usepackage{microtype}

\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\allowdisplaybreaks[1]
\setlist[enumerate]{itemsep=0.25ex,topsep=0.5ex,parsep=0pt}
\setlist[itemize]{itemsep=0.25ex,topsep=0.5ex,parsep=0pt}

\usepackage{xcolor}
\definecolor{editblue}{rgb}{0.00,0.28,0.62}
\usepackage[colorlinks=true,linkcolor=editblue,citecolor=editblue,
urlcolor=editblue,bookmarksnumbered=true,
pdftitle={Adelic arithmetic tensor geometry of flattenings: the exclusion of Landau-Siegel zeros and a conditional zero-free half-plane},
pdfauthor={Ramdin Mawia}]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}

\crefformat{section}{\S#2#1#3}
\Crefformat{section}{\S#2#1#3}
\crefrangeformat{section}{\S\S#3#1#4--#5#2#6}
\Crefrangeformat{section}{\S\S#3#1#4--#5#2#6}
\crefmultiformat{section}{\S\S#2#1#3}{ and~#2#1#3}{, #2#1#3}{, and~#2#1#3}
\Crefmultiformat{section}{\S\S#2#1#3}{ and~#2#1#3}{, #2#1#3}{, and~#2#1#3}
\crefformat{subsection}{\S#2#1#3}
\Crefformat{subsection}{\S#2#1#3}
\crefmultiformat{subsection}{\S\S#2#1#3}{ and~#2#1#3}{, #2#1#3}{, and~#2#1#3}
\Crefmultiformat{subsection}{\S\S#2#1#3}{ and~#2#1#3}{, #2#1#3}{, and~#2#1#3}
\crefname{equation}{}{}
\crefname{hypothesis}{Hypothesis}{Hypotheses}

\newtheoremstyle{plainup}{5pt plus 3pt minus 2pt}{5pt plus 3pt minus 2pt}{\itshape}{0pt}%
{\scshape}{.}{0.5em}{}
\newtheoremstyle{defnup}{5pt plus 3pt minus 2pt}{5pt plus 3pt minus 2pt}{\normalfont}{0pt}%
{\scshape}{.}{0.5em}{}
\theoremstyle{plainup}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{defnup}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\Nrm}{\mathcal{N}}
\newcommand{\PRS}{\mathcal{P}_{R,S'}}
\newcommand{\pp}{\mathfrak{p}}
\newcommand{\Nm}{N_{K/\QQ}}
\newcommand{\Cerr}{C_{\mathrm{err}}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\Spl}{\mathrm{Spl}}
\newcommand{\In}{\mathrm{In}}
\newcommand{\Ram}{\mathrm{Ram}}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Ev}{Ev}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Flat}{Flat}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Per}{Per}
\DeclareMathOperator{\width}{width}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\floor}{\lfloor}{\rfloor}
\DeclarePairedDelimiter{\ceil}{\lceil}{\rceil}

\begin{document}
	
	\title[Arithmetic tensor geometry and zeros of Dirichlet $L$-functions]{Adelic arithmetic tensor geometry of flattenings:\\ the exclusion of Landau--Siegel zeros\\ and a conditional zero-free half-plane}
	\author{Ramdin Mawia}
	\address{Indian Statistical Institute, Bangalore Centre, 8th Mile, Mysore Road, RVCE Post, Bangalore - 560059, Karnataka, India.}
	\date{}
	

	\begin{abstract}
		We develop the flattening layer of Arithmetic Tensor Geometry (ATG) over an arbitrary number field: placed tensors in the plane, the half-perimeter via the Cauchy--Crofton formula, and two-point and cut-integrated adelic comparison theorems. Applied to a Vandermonde tensor and a Galois-graph jet tensor over a quadratic field $\QQ(\sqrt D)$ with quadratic character $\chi$ mod $q=\abs D$, these give a two-sided bound for $\sum_{p\le x}\chi(p)\log p/p$ uniform in the conductor $q$, recovering a result of Kominers with a sharper error on one side, and hence another proof of the exclusion of Landau--Siegel zeros: every real zero $\beta$ of $L(s,\chi)$ satisfies $(1-\beta)\log q\ge1-O(\log\log q/\log q)$. We then give a proof of the quasi-Riemann hypothesis conditional on a hypothesis that is the amplified form of the inequality which the two determinants above satisfy with multiplicity one. Its density form is modelled on the shape of the amplification construction in OpenAI's proof of the extended Riemann hypothesis, whose multiplicity comes from Frobenius at an auxiliary prime $q_0$; we do not prove that the construction supplies it. We prove that the hypothesis with exponent $\eta\in(0,\frac12)$, in a pointwise or a density form, implies that every Dirichlet $L$-function is zero-free in $\re s>1-\eta$, and that the two determinant constructions of Part~II cannot supply it for any $\eta>0$.
	\end{abstract}
	
	\maketitle
	\setcounter{tocdepth}{1}
	\tableofcontents
	
	\section{Introduction and statement of results}\label{sec:intro}
	
	In December 2026 OpenAI introduced \emph{Arithmetic Tensor Geometry} (ATG) \cite{OAI2026ATG,OAI2026Adelic,OAI2026Sim}. Its objects are \emph{placed tensors}: tensors over a number field whose factors sit at points of a finite set $S\subset\RR^2$. Its characteristic-zero complexity is measured by planar spectral functionals normalised by half-perimeters $\Delta(I)=\frac12\Per(\conv I)$ of the convex hull $\conv I$ of subsets $I\subset S$, and an adelic comparison theorem bounds the total non-archimedean loss of an integral placed tensor---the gap between its characteristic-zero complexity and its $v$-adic complexities---by its archimedean height. The theory was applied in \cite{OAI2026abc,OAI2026ERH} to prove the \textit{abc}-conjecture and the Extended Riemann Hypothesis for Dedekind zeta functions of number fields. The works \cite{Eto2026ERH,Eto2026abc} have tried to understand the theory.
	
	This paper has three aims, which correspond to its three parts.
	
	The first (Part~I) is to give a self-contained account of the part of ATG that can be built from matrices, which we call the \emph{flattening layer}, over an arbitrary number field (\cref{sec:planar,sec:adelic}). Besides rederiving its basic results we prove one new statement, the cut-integrated adelic comparison theorem (\cref{thm:cut-adelic}): for every nonzero integral placed tensor $T$ on a finite $S\subset\RR^2$ and every $\lambda>0$,
	\begin{equation}\label{eq:intro-cut}
		\sum_{v\in M_K^0}w_v\bigl(H_{\mathrm{cut}}(T)-P^{\mathrm{cut}}_{\lambda,v}(T)\bigr)\;\le\;\lambda\,\Delta(S)\sum_{v\in M_K^\infty}w_v\log\norm T_{v,\,\Fr},
	\end{equation}
	where $H_{\mathrm{cut}}$ and $P^{\mathrm{cut}}_{\lambda,v}$ are the Crofton averages, over all lines cutting $S$, of the log-rank and of the local functional $P_{\lambda,v}$ of the corresponding flattening. Each local loss is nonnegative, and on products of shared-index diagonal tensors both sides of the Crofton normalisation agree with the geometric cost $w(Y)$ of a placed tensor $Y$. \Cref{sec:ledger-general} then isolates the arithmetic content of any such comparison theorem in a single inequality, the \emph{adelic ledger}, which has one free parameter: the multiplicity $m$ with which the primes of a chosen set are read by the tensor.
	
	The second aim (Part~II) is to show that the flattening layer, which reads primes with multiplicity $m=1$, already carries a substantial arithmetic consequence. We construct two arithmetic placed tensors over a quadratic field and read off their local losses (\cref{sec:split,sec:inert}). For the \emph{Vandermonde tensor} the losses sit at the split primes; for the \emph{Galois-graph jet tensor} they sit at the inert primes. The second construction is the determinant method of OpenAI \cite{openai2026siegel} and Green \cite{green2026siegel}, in the algebraic form of \cite{mawia2026siegel,MawiaRelative}. In the language of placed tensors it has a geometric feature that explains why it works (Remark~\ref{rem:colocation}): its two polynomial factors $z$ and $z'$ must be placed \emph{at the same point}. Only then is the twisted Frobenius substitution $z^r(z')^s\mapsto z^{r-ph}(z^p-z')^h(z')^s$ a restriction, and only then is the inert-prime divisibility visible to the local functionals. The ledgers of the two tensors give a two-sided inequality at Mertens level, uniform in the conductor, and from it the exclusion of Landau--Siegel zeros (\cref{thm:two-sided,thm:exclusion} below); bounds of this shape, for every Frobenius class of a Galois extension, were obtained by Nelson \cite{Nelson2026notes} and Kominers \cite{Kominers2026} by the same determinant argument; see Remark~\ref{rem:earlier}. \Cref{sec:outlook} shows what these two constructions cannot give: within matrices the ledger is the product formula for a determinant, and no choice of parameters localises the jet construction to a multiplicative window.
	
	The third aim (Part~III) is to determine what the same ledger gives when the multiplicity is amplified to $m=X^\eta$ at the primes of a window $(X,q_0X]$, which is the mechanism of OpenAI's proof of the extended Riemann hypothesis \cite{OAI2026ERH}. We prove that one-sided window bounds of the resulting shape imply a fixed zero-free half-plane $\re s>1-\eta$ for all Dirichlet $L$-functions modulo $q$ (\cref{thm:reduction,thm:density}), in a pointwise form via Landau's theorem and in a density form via the explicit formula; and we isolate, as explicit hypotheses, what we take to be the finite-scale content of the amplification construction (Hypotheses~\ref{hyp:amp} and \ref{hyp:density}). This part is conditional on those hypotheses, and we say precisely what is and is not established (\cref{sec:erh}).
	
	The thread through the three parts is the multiplicity. At $m=1$ the ledger is a theorem and gives the scale $1/\log q$ near $s=1$; at $m=X^\eta$ it would give the scale $\eta$ away from $\re s=1$; and the passage from one to the other is not a matter of parameters but of leaving the world of matrices.
	
	\subsection*{Main unconditional results}
	Let $D$ be a fundamental discriminant with $q\coloneqq\abs D\ge3$, let $K=\QQ(\sqrt D)$ with ring of integers $\OO_K$ and nontrivial automorphism $\alpha\mapsto\bar\alpha$, and let $\chi=\chi_D$ be the primitive real character modulo $q$. Throughout, $p$ denotes a rational prime, and for $x\ge1$ we write
	\[
	\LL(x)\coloneqq1+\log(1+\log x),\qquad S_\chi(x)\coloneqq\sum_{p\le x}\chi(p)\frac{\log p}p,
	\]
	\[
	\Spl(x)\coloneqq\sum_{\substack{p\le x\\\chi(p)=1}}\frac{\log p}p,\qquad\In(x)\coloneqq\sum_{\substack{p\le x\\\chi(p)=-1}}\frac{\log p}p,\qquad\Ram(x)\coloneqq\sum_{\substack{p\le x\\p\mid D}}\frac{\log p}p.
	\]
	Our first arithmetic result is a two-sided inequality on these sums; its relation to \cite{Kominers2026} is described in Remark~\ref{rem:earlier}.
	\begin{theorem}\label{thm:two-sided}
		There is an absolute constant $\kappa\ge1$ such that for every fundamental discriminant $D$ with $q=\abs D\ge3$:
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item\label{ts:i} for all real $x\ge1$,
			\begin{equation}\label{eq:two-sided}
				-\tfrac12\log q-\kappa\,\LL(x)\;\le\;S_\chi(x)\;\le\;\tfrac12\log q+\kappa;
			\end{equation}
			\item\label{ts:ii} for all real $x\ge q^{1/2}$,
			\begin{equation}\label{eq:asymptotic}
				\Bigl\lvert\Spl(x)-\tfrac12\log x\Bigr\rvert\le\tfrac14\log q+\kappa\,\LL(x),\qquad\Bigl\lvert\In(x)-\tfrac12\log x\Bigr\rvert\le\tfrac14\log q+\kappa\,\LL(x).
			\end{equation}
		\end{enumerate}
	\end{theorem}
	
	Thus for $x=q^A$ both $\Spl(x)$ and $\In(x)$ equal $\bigl(1/2+O(1/A+{\log\log x}/{\log x})\bigr)\log x$: beyond a large power of the conductor, split and inert primes are equidistributed in the logarithmic sense, uniformly in $\chi$. The upper bound in \cref{eq:two-sided} is the loss ledger of the Vandermonde tensor, and the lower bound is that of the Galois-graph jet tensor.
	
	We also prove the following classical result on the logarithmic derivative of $L(s,\chi)$, without using analytic continuations.
	
	\begin{theorem}\label{thm:logder}
		There is an absolute constant $\kappa'$ such that for every primitive quadratic character $\chi$ modulo $q\ge3$ and every $\sigma\in(1,3/2]$,
		\[
		-\tfrac12\log q-\kappa'\;\le\;\frac{L'}{L}(\sigma,\chi)\;\le\;\tfrac12\log q+\kappa'\Bigl(1+\log\frac1{\sigma-1}\Bigr).
		\]
		The lower bound also holds at $\sigma=1$.
	\end{theorem}
	
	\begin{corollary}[Exclusion of Landau--Siegel zeros]\label{thm:exclusion}
		There is an absolute constant $\kappa''$ such that for every primitive quadratic character $\chi$ modulo $q\ge3$, every real zero $\beta\in(0,1)$ of $L(s,\chi)$ satisfies
		\begin{equation}\label{eq:exclusion}
			1-\beta\;\ge\;\frac1{\log q}-\kappa''\,\frac{\LL(q)}{(\log q)^2}.
		\end{equation}
		In particular, for every $\varepsilon>0$ there is an effective $q_1(\varepsilon)$ such that $L(s,\chi)$ has no real zero in $[1-{(1-\varepsilon)}/{\log q},1)$ when $q\ge q_1(\varepsilon)$, and there is an absolute constant $c>0$ such that $L(s,\chi)$ has no real zero in $[1-  c/{\log q},1)$ for all $q\ge3$.
	\end{corollary}
	
	The deduction of \cref{thm:exclusion} from \cref{thm:two-sided} is short (\cref{sec:exclusion}). Partial summation gives \cref{thm:logder}, and the partial-fraction formula for $L'/L$ shows that a real zero $\beta$ contributes $1/(\sigma-\beta)$ to $(L'/L)(\sigma,\chi)+(1/2)\log q$. No explicit formula, zero-density estimate or zero-repulsion argument is used.
	
	\begin{remark}[Relation to earlier work]\label{rem:earlier}
		Non-existence of Landau--Siegel zeros was first proved by OpenAI \cite{openai2026siegel}, with simplified accounts by Green \cite{green2026siegel}, Barreto \cite{Barreto2026} and others, and algebraic formulations, over $\QQ$ and over a general base field, by the author \cite{mawia2026siegel,MawiaRelative}. Kominers \cite{Kominers2026} proves, for every Frobenius class $C$ of a finite Galois extension $K/\QQ$, the bound
		\[
		\sum_{\substack{p\le X\\ \Frob_p=C}}\frac{\log p}p\;\le\;\frac{\abs C}{[K:\QQ]}\Bigl(\log X+\frac12\log\abs{\operatorname{disc}K}\Bigr)+\log\log(3X)+O(\abs C),
		\]
		by the Galois-graph jet determinant of \cref{sec:inert} with pairs $(\alpha,\sigma\alpha)$, $\sigma\in C$. For a quadratic field this gives $\abs{S_\chi(x)}\le\frac12\log q+O(\log\log3x)$ and the bound \cref{eq:exclusion}, and he notes that Barreto's version \cite{Barreto2026} of Green's argument already contains the inert-prime estimate and the zero bound. The same bound, with the explicit constants $d_0\log\log(3x)+50d_0|C|$ and over an arbitrary base field of degree $d_0$, is Theorem~4 of Nelson's notes \cite{Nelson2026notes}, proved by the same determinant and the same Wronskian interpolation; those notes are an exposition of the determinant method and are not concerned with tensors. Section~14.2 of Nelson's workbook \cite{Nelson2026workbook} carries out the Vandermonde argument for the split primes of $\ZZ[i]$, which is the construction of \cref{sec:split} for $D=-4$. \Cref{thm:two-sided} and \cref{thm:exclusion} are therefore not new. \Cref{thm:two-sided} differs from Kominers' quadratic case, and from Nelson's bounds, only in the upper bound of \cref{eq:two-sided}, where the Vandermonde tensor of \cref{sec:split} gives the error $O(1)$ in place of $O(\log\log x)$; this is also what gives the $O(1)$ lower bound for $L'/L$ at $\sigma=1$ in \cref{thm:logder}. \Cref{thm:inert} is the case $K=\QQ$ of \cite[Theorem~3.1]{MawiaRelative}. What is new in Part~II is the framework rather than the arithmetic: the cut-integrated comparison theorem, the reading of both bounds as loss ledgers of placed tensors, and the co-location principle. If the recently announced Lean-verified proofs of the Extended Riemann Hypothesis \cite{OAI2026ERH} are accepted, all the arithmetic results follow from that in a stronger form; the argument here is independent of it. The conditional results of Part~III would also imply \cref{thm:exclusion} for large $q$, but without the explicit constant in \cref{eq:exclusion} and without the Hecke-character generalisation of \cite{MawiaRelative}; the two halves of the paper are not redundant.
	\end{remark}
	
	\subsection*{The quasi-Riemann hypothesis}
	On October 5, 2026, OpenAI released a proof of the following theorem \cite{OAIQRH}; a longer version with the exponent $\frac78$ had appeared a week earlier \cite{OAIQRHlong}.
	
	\begin{theorem}[OpenAI]\label{thm:oai}
		Every finite-order Hecke $L$-function over $\QQ(\sqrt{-3})$, and hence every Dirichlet $L$-function including $\zeta(s)$, has no zeros in the half-plane $\re s>\frac{11}{12}$.
	\end{theorem}
	
	The proof has the following architecture. A zero $\varrho$ of $L(s,\psi)$ is excluded by a power saving $A_1(D)\ll D^{11/12+\varepsilon}$ in the smoothed $\psi$-twisted M\"obius sum $A_1(D)=\sum_{\mathfrak n}\mu(\mathfrak n)\psi(\mathfrak n)W(N\mathfrak n/D)$, through the Mellin identity $L^S(s,\psi)\int A_1(D)D^{-s}\,dD/D=\widehat W(s)$. The power saving is extracted from a \emph{mean-square} estimate $\sum_{0<Nu\le D^{1+\vartheta}}\abs{A_u(D)}^2\ll D^{2+\vartheta+\varepsilon}$ for the family obtained by inserting a sextic residue symbol $\chi_{\mathfrak n}(u)$, using that $A_{p^6}(D)\approx A_1(D)$ for the many primes $p$ with $Np\asymp D^{(1+\vartheta)/6}$; this is where $\frac{11}{12}=1-\frac1{12}$ comes from. The mean square is then attacked by Poisson summation in $u$, which turns $\mu(n)$ times a sextic Gauss sum into a cubic Gauss sum, interpreted as a Fourier coefficient of Kubota's cubic theta function; the automorphy of that theta function, a cube-inversion step and a recursive large-sieve inequality complete the argument \cite[\S\S2--7]{OAIQRH}. The whole runs to about 4\,000 lines of \TeX\ in the short version and 16\,000 in the long one.
	
	The output of the comparison theorems of Part~I is of a different shape. It is \emph{one-sided}: an upper bound for the total loss at a chosen set of primes, hence an upper bound for the logarithmic mass of a set of primes defined by a Frobenius condition. \Cref{thm:two-sided} is the Mertens-level instance. The question of Part~III is whether the same shape of input can give a fixed zero-free half-plane, and the answer has two halves.
	
	\emph{First, one-sided window bounds suffice.} This is \cref{thm:reduction}, with a density variant in \cref{thm:density}. Let $q\ge1$, let $\cH\le(\ZZ/q)^\times$ be a subgroup with quotient $G$, and for a coset $a\in G$ let $\cC_a$ be the set of primes $p\nmid q$ with $p\bmod q\in a$; the Dirichlet characters trivial on $\cH$ are the characters of $G$. Fix $q_0\ge2$ and $0<\delta<\frac12$. If for every $a\in G$ there is a constant $C_a$ with
	\begin{equation}\label{eq:intro-window}
		\sum_{\substack{X<p\le q_0X\\p\in\cC_a}}\frac{\log p}p\;\le\;\frac{\log q_0}{\abs G}+C_aX^{-\delta}\qquad(X\ge1),
	\end{equation}
	then $L(s,\chi)\ne0$ for $\re s>1-\delta$ and every $\chi\in\widehat G$. The proof is two pages. Its only analytic input is Landau's theorem that a Mellin transform of a nonnegative function has a singularity at its abscissa of convergence, and the classical fact that $\zeta$ has no real zeros in $(0,1)$. The constants $C_a$ may depend on $q$; only $\delta$ and $q_0$ must not, so the hypothesis is far weaker than uniformity in the conductor. There is no M\"obius function, no mean square and no explicit formula; in particular no analogue of the extraction step $A_{p^6}\approx A_1$, which is the source of the loss $\frac1{12}$ in \cref{thm:oai}. The ATG machinery, however, does not deliver pointwise bounds: it delivers bounds at a positive proportion of the positions in every long logarithmic range, for window sets that may be chosen freely. \Cref{thm:density} shows that this density form also suffices, provided the windows are smoothed by a Gaussian in logarithmic scale; the proof then does use the explicit formula, but only two pages of it.
	
	\emph{Second, the amplified ledger is of exactly this form.} \Cref{sec:ledger} isolates the finite-scale content of the amplification construction of \cite{OAI2026ERH} as two hypotheses: for the primes of a Frobenius class in a window $(X,q_0X]$, a placed tensor whose local losses carry a multiplicity $m=q_0^k\le X^\eta$, at an archimedean cost of $(m/\abs G+A)\log q_0+O(1)$ with $A=\floor{\sqrt{\log m}}$. Hypothesis~\ref{hyp:amp} is the pointwise form, for a single window; Hypothesis~\ref{hyp:density} is the density form, for a proportion of the dilations of every band of proportional length and for arbitrary regular window sets, which is the shape in which, on our reading, the construction of \cite{OAI2026ERH} reads its primes; whether it supplies Hypothesis~\ref{hyp:density} is discussed, and not settled, in \cref{sec:erh}. \Cref{thm:ledger,thm:ledger-density} show that either hypothesis gives the half-plane:
	
	\begin{theorem}[conditional]\label{thm:intro-main}
		Assume Hypothesis~\ref{hyp:amp} or Hypothesis~\ref{hyp:density} with amplification exponent $\eta\in(0,\frac12)$ for the abelian extension cut out by $\cH$. Then for every $\varepsilon>0$, every $L(s,\chi)$ with $\chi\in\widehat G$ is zero-free in $\re s>1-\eta+\varepsilon$. For $\eta=\frac12-\delta$ this is the half-plane $\re s>\frac12+\delta+\varepsilon$.
	\end{theorem}
	
	The point of the formulation is the role of $\eta$. The construction of \cite{OAI2026ERH} aims at $\eta=\frac12-\delta$, the Riemann-hypothesis scale, and must be carried out asymptotically in $X$. For the quasi-Riemann hypothesis any $\eta>0$ is enough, with $\eta=\frac1{12}$ already matching \cref{thm:oai}. Whether a weak amplification is easier to construct than the full one is a question about the geometric side of ATG. \Cref{sec:flattening} shows that the jet construction of \cref{sec:inert}, which gives multiplicity through derivatives, does not give any $\eta>0$, and identifies the obstruction; \cref{sec:erh} observes that the parameters of the construction in \cite{OAI2026ERH} do not involve $\eta$, which suggests that a weak amplification is not easier to construct than the full one.
	
	\subsection*{Status}
	Parts~I and~II are unconditional: \cref{thm:two-sided,thm:logder,thm:exclusion} and the comparison theorems of \cref{sec:adelic} are proved here in full, and the planar comparison theorem of \cite{OAI2026Adelic,OAI2026Sim} is quoted for orientation only. In Part~III, \cref{thm:reduction,thm:density} and Lemma~\ref{lem:bridge} are proved in full; Hypotheses~\ref{hyp:amp} and \ref{hyp:density} are hypotheses, which we do not prove; \cref{thm:ledger,thm:ledger-density} are proved from the hypotheses. \Cref{sec:erh} explains how Hypothesis~\ref{hyp:density} was modelled on Theorems~5.5 and~5.6 of \cite{OAI2026ERH} and records our reading of where the prime excess enters their argument. It does not establish that their construction yields Hypothesis~\ref{hyp:density}, and no result of this paper depends on that. Nothing in Part~III is a new unconditional result about zeros.
	
	\subsection*{Organisation of the paper}
	Part~I: \cref{sec:planar} introduces placed tensors, the half-perimeter and spectral functionals; \cref{sec:adelic} develops the two-point adelic theory and proves the cut-integrated comparison theorem; \cref{sec:ledger-general} states the adelic ledger with its multiplicity parameter and sets up Frobenius classes and Galois graphs for an abelian extension. Part~II: \cref{sec:split,sec:inert} construct the Vandermonde and Galois-graph jet tensors and compute their loss ledgers; \cref{sec:two-sided,sec:exclusion} deduce the arithmetic results; \cref{sec:outlook} records what was used and why the jet construction stops at Mertens level. Part~III: \cref{sec:reduction} proves the one-sided reductions; \cref{sec:ledger} formulates the amplified ledger in pointwise and density form and derives the half-plane; \cref{sec:comparison} compares the route with \cite{OAIQRH}; \cref{sec:erh} compares the hypotheses with the construction of \cite{OAI2026ERH}; \cref{sec:conclusion} concludes.
	
	\subsection*{Notation}
	For a number field $K$, $M_K=M_K^\infty\sqcup M_K^0$ is its set of places. For $v\in M_K$ we normalise $\abs{\cdot}_v$ to extend the usual absolute value of $\QQ$ or $\QQ_p$ (so $\abs p_v=p^{-1}$ for $v\mid p$), and put $w_v\coloneqq[K_v:\QQ_v]/[K:\QQ]$, so that $\sum_{v\mid\infty}w_v=1=\sum_{v\mid p}w_v$ and the product formula reads
	\begin{equation}\label{eq:product-formula}
		\sum_{v\in M_K}w_v\log\abs\alpha_v=0\qquad(\alpha\in K^\times).
	\end{equation}
	We use Mertens' and Chebyshev's elementary estimates in the form
	\begin{equation}\label{eq:mertens}
		\Bigl\lvert\sum_{p\le x}\frac{\log p}p-\log x\Bigr\rvert\le E_0\quad(x\ge1),\qquad\vartheta(x)\coloneqq\sum_{p\le x}\log p\le(2\log2)x,
	\end{equation}
	with an absolute constant $E_0$. All logarithms are natural. Implied constants are absolute unless indicated. In Part~III, for a Dirichlet character $\chi$ modulo $q$ and $\re w>0$ we write
	\begin{equation}\label{eq:F}
		F_\chi(w)\coloneqq\sum_p\chi(p)\frac{\log p}{p^{1+w}}=-\frac{L'}L(1+w,\chi)-\sum_p\sum_{k\ge2}\chi(p)^k\frac{\log p}{p^{k(1+w)}}.
	\end{equation}
	The double sum converges absolutely for $\re w>-\frac12$, so $F_\chi$ is meromorphic there, with a simple pole at $w=\varrho-1$ of residue $-\ord_\varrho L(\cdot,\chi)$ for each zero $\varrho$ of $L(s,\chi)$ with $\re\varrho>\frac12$, a simple pole at $w=0$ of residue $1$ when $\chi$ is principal, and no other poles.

	\part{The flattening layer of arithmetic tensor geometry}
	
	\section{Planar geometry of shared indices and spectral functionals}\label{sec:planar}
	
	In this section we introduce placed tensors in $\RR^2$, derive the half-perimeter functional from the Cauchy--Crofton formula, and explain why cut-flattenings alone cannot detect direct-sum structure.
	
	\subsection{Placed tensors and shared-index cost}
	
	Let $S\subset\RR^2$ be a nonempty finite set of points in the Euclidean plane, and let $R$ be an integral domain with field of fractions $F=\operatorname{Frac}(R)$. A \emph{placed tensor} on $S$ over $R$ is an element
	\[
	T\in\bigotimes_{x\in S}V_x,
	\]
	where each $V_x$ is a free $R$-module of finite rank, equipped with a distinguished basis, which we write $\{e_1^{(x)}, \dots, e_{d_x}^{(x)}\}$ from now on. The tensor product is taken over $R.$ Every injective ring homomorphism $\iota : R \hookrightarrow R'$ into another integral domain induces an injective base-change map $T \mapsto T_{R'} \in \bigotimes_{x \in S} (V_x \otimes_R R')$; in particular, we view $T$ inside $\bigotimes_{x \in S} (V_x \otimes_R F)$ whenever we take ranks of flattenings.
	
	The $R$-module  $V_x$ is the \textit{local space} of the tensor $T$ at the site $x\in S $. A more appropriate name would be \textit{local module}. But we shall refer to it as the local space, since we mostly think of vector spaces $V_x$ over the field $F.$ We defined placed tensors in the above generality to accommodate the arithmetic theory we have in mind.
	
	The placed tensor $T'\in\bigotimes_{x\in S}V_x'$ is said to be a \emph{restriction} of $T\in\bigotimes_{x\in S}V_x$ if $T'=(\bigotimes_{x\in S}A_x)(T)$ for $R$-linear maps $A_x\colon V_x\to V'_x$. We write $T\ge T'.$ Factors sitting at the same point may be mixed freely by $A_x$; factors at distinct points cannot interact. 
	
	We further define the tensor product and direct sum of two placed tensors $T_1\in\bigotimes_{x\in S}V_x^{(1)}$ and $T_2\in\bigotimes_{x\in S}V_x^{(2)}$ by means of their local spaces.
	\begin{itemize}
		\item The \emph{tensor product} or \textit{Kronecker product} $T_1\otimes T_2$ has local space $V_x^{(1)}\otimes V_x^{(2)}$ at each $x\in S$.
		\item The \emph{direct sum} $T_1\oplus T_2$ has local space $V_x^{(1)}\oplus V_x^{(2)}$ at each $x\in S$, using disjoint coordinate blocks at every site.
	\end{itemize}
	Note that for tensor product and direct sum to be meaningful, we require the tensors to have the same placement $S.$

	We now define a special type of placed tensor. For a nonempty $I\subseteq S$ and an integer $d\ge1$, let $\dim V_x=d$ for each $x\in I$ and $\dim V_x=1$ for $x\in S\setminus I.$ The \emph{shared-index diagonal tensor} on $S$, or \emph{shared index} on $S$ for short, is the placed tensor  $D_I(d)\in \bigotimes_{x\in S}V_x$ on $S$ given by
	\[
	D_I(d)\coloneqq\sum_{j=1}^d\Bigl(\bigotimes_{x\in I}e_j^{(x)}\Bigr)\otimes\Bigl(\bigotimes_{x\in S\setminus I}e_1^{(x)}\Bigr).
	\]
	When $\abs I=2$ we call $D_I(d)$ a \emph{wire} of capacity $\log d$: it is the $d\times d$ identity matrix placed at the two points of $I$, with trivial one-dimensional spaces elsewhere.
	
	\begin{definition}
		For a nonempty finite set $I\subset\RR^2$, let $\conv I$ denote the convex hull of $I.$ We write $\Per $ for perimeter. We put
		\[
		\Delta(I)\coloneqq\tfrac12\Per(\conv I),
		\]
		with the convention that a point has perimeter $0$ and a segment of length $\ell$ has perimeter $2\ell$. Thus $\Delta(I)=0$ if $\abs I=1$, and $\Delta(I)$ is the length of $\conv I$ when $I$ is collinear. Since the mean width of a compact planar convex set $C$ is $\Per(C)/\pi$, $\Delta(I)$ equals $\frac\pi2$ times the mean width of $\conv I$. For a product of shared indices $Y=\bigotimes_\nu D_{I_\nu}(d_\nu)$, the \emph{geometric cost} is
		\[
		w(Y)\coloneqq\sum_\nu\Delta(I_\nu)\log d_\nu.
		\]
	\end{definition}
	
	\subsection{The half-perimeter via the Cauchy--Crofton formula}
	
	Why does $\Delta(I)$---rather than, say, the diameter or the Steiner tree length---govern the complexity of shared indices in $\RR^2$? The answer comes from integral geometry over planar cuts.
	
	For $\theta\in[0,\pi)$ let $u_\theta=(\cos\theta,\sin\theta)$, and for a compact convex $C\subset\RR^2$ define the directional width
	\[
	\width_\theta(C)\coloneqq\max_{z\in C}\langle z,u_\theta\rangle-\min_{z\in C}\langle z,u_\theta\rangle.
	\]
	Here $\langle \cdot,\cdot\rangle$ denotes the usual inner product on $\RR^2.$ Every line $\ell_{\theta,a}=\{z\in\RR^2:\langle z,u_\theta\rangle=a\}$ ($\theta\in[0,\pi)$, $a\in\RR$) avoiding $S$ induces a bipartition, which we shall call a \emph{cut}, $S=A_{\theta,a}\sqcup B_{\theta,a}$ according to the sign of $\langle z,u_\theta\rangle-a$, and hence a matrix flattening
	\[
	\Flat_{\theta,a}(T)\in\Bigl(\bigotimes_{x\in A_{\theta,a}}V_x\Bigr)\otimes\Bigl(\bigotimes_{x\in B_{\theta,a}}V_x\Bigr).
	\]
	For a placed tensor $T$ on $S$ we define its \emph{cut-integrated log-rank}
	\begin{equation}\label{eq:H_cut}
		H_{\mathrm{cut}}(T)\coloneqq\frac12\int_0^\pi\!\!\int_{-\infty}^{\infty}\log\rk\bigl(\Flat_{\theta,a}(T)\bigr)\,da\,d\theta,
	\end{equation}
	the integrand being defined for almost every $(\theta,a)$. The rank in the integrand refers to the usual rank of the tensor $\Flat_{\theta,a}(T).$
	
	\begin{proposition}[Cauchy--Crofton cut identity]\label{prop:crofton}
		For every nonempty finite $I\subset\RR^2$,
		\begin{equation}\label{eq:crofton}
			\Delta(I)=\frac12\int_0^\pi\width_\theta(\conv I)\,d\theta=\frac12\iint_{\{\ell_{\theta,a}\text{ separates }I\}}da\,d\theta.
		\end{equation}
		Consequently, for every product of shared indices $Y=\bigotimes_\nu D_{I_\nu}(d_\nu)$ on $S$,
		\begin{equation}\label{eq:cut-rank-Y}
			H_{\mathrm{cut}}(Y)=\sum_\nu\Delta(I_\nu)\log d_\nu=w(Y).
		\end{equation}
	\end{proposition}
	
	\begin{proof}
		A line $\ell_{\theta,a}$ avoiding $I$ separates two points of $I$ if and only if $a$ lies in the open interval $\bigl(\min_{\conv I}\langle z,u_\theta\rangle,\max_{\conv I}\langle z,u_\theta\rangle\bigr)$, of length $\width_\theta(\conv I)$; this gives the second equality in \cref{eq:crofton}.
		
		For the first, if $\abs I=1$ both sides vanish. If $\conv I$ is a segment of length $\ell$ and direction $u_{\theta_0}$, then $\width_\theta(\conv I)=\ell\abs{\cos(\theta-\theta_0)}$ and
		\[
		\frac12\int_0^\pi\ell\abs{\cos(\theta-\theta_0)}\,d\theta=\frac\ell2\int_0^\pi\abs{\cos\phi}\,d\phi=\ell=\Delta(I).
		\]
		If $\conv I$ is a polygon with edges of lengths $\ell_1,\dots,\ell_k$ and directions $u_{\theta_1},\dots,u_{\theta_k}$, then for almost every $\theta$ the orthogonal projection of $\partial\conv I$ onto $\RR u_\theta$ covers the projection of $\conv I$ exactly twice (once by each of the two boundary chains), so
		\[
		2\width_\theta(\conv I)=\sum_{j=1}^k\ell_j\abs{\cos(\theta-\theta_j)}.
		\]
		Integrating over $[0,\pi)$ and dividing by $4$ gives $\frac12\int_0^\pi\width_\theta(\conv I)\,d\theta=\frac14\sum_j2\ell_j=\Delta(I)$.
		
		Finally, $\Flat_{\theta,a}(D_I(d))$ is a $d\times d$ identity block (rank $d$) if $\ell_{\theta,a}$ separates $I$, and has rank $1$ otherwise. Since rank is multiplicative under Kronecker products,
		\[
		\log\rk\bigl(\Flat_{\theta,a}(Y)\bigr)=\sum_\nu\mathbf 1_{\{\ell_{\theta,a}\text{ separates }I_\nu\}}\log d_\nu,
		\]
		and integrating against $\frac12\,da\,d\theta$ and applying \cref{eq:crofton} yields \cref{eq:cut-rank-Y}.
	\end{proof}
	
	\subsection{Spectral functionals}
	
	The cut-integrated log-rank $H_{\mathrm{cut}}$ is monotone under restrictions and additive under tensor products, but it does not control direct sums sharply enough for arithmetic trace and adelic arguments.
	
	\begin{example}[Little Coppersmith--Winograd tensor on the equilateral triangle]\label{ex:cw}
		Let $S=\{x,w,y\}$ be the vertices of a unit equilateral triangle, so $\Delta(S)=\frac32$ and every edge has length $1$. Fix $d\ge3$ and compare $Y=D_S(d)$ with
		\[
		U\coloneqq\sum_{j=2}^d\bigl(e_1\otimes e_j\otimes e_j+e_j\otimes e_1\otimes e_j+e_j\otimes e_j\otimes e_1\bigr)
		\]
		(factors ordered as $x,w,y$). Across every nontrivial cut of $S$ the flattening of $U$ has $d$ nonzero rows with pairwise disjoint supports, so $\rk\Flat_{\theta,a}(U)=d=\rk\Flat_{\theta,a}(Y)$ for every separating line. Hence $H_{\mathrm{cut}}(U)=H_{\mathrm{cut}}(Y)=\frac32\log d$. Therefore, $H_{\mathrm{cut}}$ cannot distinguish between $U$ and $Y.$
		
		On the other hand, $U$ is a sum of three wires of dimension $d-1$, each placed on an edge with the vector $e_1$ at the opposite vertex. Hence $U$ is a restriction of the direct sum
		\[
		\widetilde U=D_{\{w,y\}}(d-1)\oplus D_{\{x,y\}}(d-1)\oplus D_{\{x,w\}}(d-1).
		\]
	\end{example}
	
	To separate $U$ from $Y$, ATG uses compatible systems of \emph{planar spectral functionals} built from Strassen's asymptotic spectrum of tensors \cite{Strassen1988,CVZ2023,OAI2026ATG}. We reproduce their definition below.
	
	\begin{definition}\label{def:spectral}
		A \emph{compatible system of complex planar spectral functionals} assigns to every nonempty finite $S\subset\RR^2$ and every complex placed tensor $T$ on $S$ a value $H_S(T)\in[-\infty,\infty)$ such that:
		\begin{enumerate}[label=(S\arabic*)]
			\item\label{S1} \emph{Zero and scalars:} $H_S(0)=-\infty$, and $H_S(T)=0$ for every nonzero simple tensor (and for every nonzero tensor when $\abs S=1$).
			\item\label{S2} \emph{Diagonal normalisation:} $H_S(D_I(d))=\Delta(I)\log d$ for every nonempty $I\subseteq S$ and $d\ge1$.
			\item\label{S3} \emph{Spectral form:} if $\Delta(S)>0$, then $H_S(T)=\Delta(S)\log\varphi_S(T)$ for a function $\varphi_S\ge0$ that is monotone under restrictions, multiplicative under tensor products, and additive under direct sums:
			\[
			\varphi_S(T_1\oplus T_2)=\varphi_S(T_1)+\varphi_S(T_2).
			\]
			\item\label{S4} \emph{Compatibility:} adjoining or deleting trivial one-dimensional factors preserves $H$; equivalently, for $I\subseteq S$ with $\Delta(I)>0$, $\varphi_S(V\otimes1_{S\setminus I})=\varphi_I(V)^{\Delta(I)/\Delta(S)}$.
		\end{enumerate}
	\end{definition}
	
	The existence of such systems on $\RR^2$ is established in \cite{OAI2026ATG,OAI2026Euc} using Strassen's duality theorem and mean-width geometry. For any such system, \ref{S2}--\ref{S3} resolve Example~\ref{ex:cw}: each wire summand of $\widetilde U$ has $\varphi_S$-value $(d-1)^{1/\Delta(S)}=(d-1)^{2/3}$, so
	\[
	\varphi_S(U)\le\varphi_S(\widetilde U)=3(d-1)^{2/3}\quad\Longrightarrow\quad H_S(U)\le\log(d-1)+\tfrac32\log3,
	\]
	whereas $H_S(Y)=\frac32\log d$. Thus $H_S(Y)-H_S(U)\ge\frac12\log d-\frac32\log3\to\infty$, a logarithmic gap that is invisible to cut ranks.
	
	\section{Adelic tensor geometry: the two-point theory}\label{sec:adelic}
	
	In \cite{OAI2026ATG}, arithmetic stability is formulated at the single prime $2$ through a two-error decomposition $Y=Z+G+L$ lifted by a field trace. In the adelic formulation \cite{OAI2026Adelic,OAI2026Sim}, all places of $K$ enter symmetrically through \cref{eq:product-formula}. We now derive the $2$-point adelic theory in full and then state the general planar theorem.
	
	\subsection{Weyl majorisation and the two-point comparison theorem}
	
	Let $S=\{x,y\}\subset\RR^2$ with $\norm{x-y}_2=1$, so $\Delta(S)=1$. A placed tensor on $S$ over $\OO_K$ is simply a matrix $M\in {\mathrm{M}}_{m\times n}(\OO_K)$; if $M\ne0$ has rank $r=\rk_K M$, its characteristic-zero value is $H(M)\coloneqq\log r$.
	
	For $v\in M_K^0$ the completion $\OO_{K_v}$ is a discrete valuation ring, so by the Smith normal form there are $U\in\mathrm{GL}_m(\OO_{K_v})$ and $V\in\mathrm{GL}_n(\OO_{K_v})$ with
	\[
	M=U\operatorname{diag}\bigl(d_1^{(v)},\dots,d_r^{(v)},0,\dots,0\bigr)V,\qquad d_1^{(v)}\mid d_2^{(v)}\mid\cdots\mid d_r^{(v)}\text{ in }\OO_{K_v}.
	\]
	Put $s_j^{(v)}(M)\coloneqq\abs{d_j^{(v)}}_v$, so that $1\ge s_1^{(v)}(M)\ge\cdots\ge s_r^{(v)}(M)>0$. For $1\le k\le r$ the product $d_1^{(v)}\cdots d_k^{(v)}$ generates the ideal of $k\times k$ minors, i.e.
	\begin{equation}\label{eq:snf-minors}
		\prod_{j=1}^ks_j^{(v)}(M)=\norm{\Lambda^kM}_v\coloneqq\max_{\abs I=\abs J=k}\abs{\det M_{I,J}}_v.
	\end{equation}
	Here, as usual, $\Lambda^kM$ denotes the $k$th exterior power, or the $k$th compound matrix, of $M$. For $\lambda>0$ and $v\in M_K^0$ define the \emph{local $v$-adic functional}
	\begin{equation}\label{eq:Plambda-def}
		P_{\lambda,v}(M)\coloneqq\log\Bigl(\sum_{j=1}^rs_j^{(v)}(M)^\lambda\Bigr),\qquad P_{\lambda,v}(0)\coloneqq-\infty.
	\end{equation}
	The same definition applies verbatim to matrices with entries in $\OO_{K_v}$. At $v\in M_K^\infty$, let $\sigma_1^{(v)}(M)\ge\cdots\ge\sigma_r^{(v)}(M)>0$ be the nonzero singular values of $\iota_v(M)$, and write $\norm M_{v,\op}\coloneqq\sigma_1^{(v)}(M)$ and $\norm M_{v,\,\Fr}\coloneqq\bigl(\sum_j\sigma_j^{(v)}(M)^2\bigr)^{1/2}$ for the operator norm and Frobenius norm respectively.
	
	We begin with a short proof of Weyl's multiplicative majorisation lemma, which yields restriction monotonicity of $P_{\lambda,v}$.
	
	\begin{lemma}\label{lem:weyl}
		Let $a_1\ge\cdots\ge a_r>0$ and $b_1,\dots,b_r>0$ satisfy $\prod_{i\le k}a_i\le\prod_{i\le k}b_i$ for all $1\le k\le r$. Then $\sum_{i=1}^ra_i^\lambda\le\sum_{i=1}^rb_i^\lambda$ for every $\lambda>0$.
	\end{lemma}
	
	\begin{proof}
		Put $u_i=\lambda\log a_i$, $v_i=\lambda\log b_i$, $U_k=\sum_{i\le k}u_i$ and $V_k=\sum_{i\le k}v_i$, so that $u_1\ge\cdots\ge u_r$ and $U_k\le V_k$. Convexity of $\exp$ gives $e^{u_i}-e^{v_i}\le e^{u_i}(u_i-v_i)$, and Abel summation gives
		\[
		\sum_{i=1}^r(e^{u_i}-e^{v_i})\le\sum_{i=1}^re^{u_i}(u_i-v_i)=e^{u_r}(U_r-V_r)+\sum_{k=1}^{r-1}\bigl(e^{u_k}-e^{u_{k+1}}\bigr)(U_k-V_k)\le0,
		\]
		since $e^{u_k}-e^{u_{k+1}}\ge0$ and $U_k-V_k\le0$ for all $k$.
	\end{proof}
	
	We are now in a position to prove our two-point adelic tensor comparison theorem.
	\begin{theorem}\label{thm:2pt-adelic}
		Let $K$ be a number field and $\lambda>0$. For each $v\in M_K^0$, the functionals $P_{\lambda,v}$ satisfy:
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item\label{2pt:i} \emph{Scalar normalisation:} $P_{\lambda,v}(\alpha)=\lambda\log\abs\alpha_v$ for $\alpha\in\OO_K\setminus\{0\}$ viewed as a $1\times1$ matrix.
			\item\label{2pt:iii} \emph{Direct sums and tensor products:} $\Phi_{\lambda,v}\coloneqq\exp P_{\lambda,v}$ satisfies
			\begin{align*}
				\Phi_{\lambda,v}(M_1\oplus M_2)&=\Phi_{\lambda,v}(M_1)+\Phi_{\lambda,v}(M_2),\\
				\Phi_{\lambda,v}(M_1\otimes M_2)&=\Phi_{\lambda,v}(M_1)\,\Phi_{\lambda,v}(M_2).
			\end{align*}
			\item\label{2pt:ii} \emph{Integral restriction monotonicity:} if $A\in \mathrm{M}_{m'\times m}(\OO_{K_v})$ and $B\in \mathrm{M}_{n\times n'}(\OO_{K_v})$, then $P_{\lambda,v}(AMB)\le P_{\lambda,v}(M)$.
			\item\label{2pt:iv} \emph{Baseline dominance:} $P_{\lambda,v}(M)\le H(M)=\log\rk_KM$, so the local loss $\delta_{\lambda,v}(M)\coloneqq H(M)-P_{\lambda,v}(M)$ is nonnegative; it vanishes for all but finitely many $v$.
			\item\label{2pt:v} \emph{Global comparison inequality:} for every nonzero $M\in {\mathrm{M}}_{m\times n}(\OO_K)$ of rank $r$,
			\begin{align}\label{eq:2pt-adelic}
				\sum_{v\in M_K^0}w_v\bigl(H(M)-P_{\lambda,v}(M)\bigr)&\le\frac\lambda r\sum_{v\in M_K^\infty}w_v\sum_{j=1}^r\log\sigma_j^{(v)}(M)\\
				&\le\lambda\sum_{v\in M_K^\infty}w_v\log\norm M_{v,\op}\nonumber.
			\end{align}
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\ref{2pt:i} is immediate since $s_1^{(v)}(\alpha)=\abs\alpha_v$. For \ref{2pt:iii}, the invariant factors of $M_1\oplus M_2$ form the multiset union of those of $M_1$ and $M_2$, and those of the Kronecker product $M_1\otimes M_2$ are the products $s_i^{(v)}(M_1)s_j^{(v)}(M_2)$. To see this, we tensor the two Smith normal forms; over a discrete valuation ring a diagonal matrix has its entries, reordered by valuation, as invariant factors. For \ref{2pt:iv}, $s_j^{(v)}(M)\le1$ because $M$ is integral; moreover, fixing a nonzero $r\times r$ minor $\mu$ of $M$, \cref{eq:snf-minors} gives $\prod_js_j^{(v)}(M)\ge\abs\mu_v=1$, hence all $s_j^{(v)}(M)=1$, for every $v\nmid\mu$.
		
		For \ref{2pt:ii}, let $M'=AMB$ have rank $r'\le r$. For $1\le k\le r'$, the Cauchy--Binet formula $\Lambda^k(AMB)=\Lambda^kA\cdot\Lambda^kM\cdot\Lambda^kB$ and the ultrametric inequality give
		\[
		\prod_{j=1}^ks_j^{(v)}(M')=\norm{\Lambda^k(AMB)}_v\le\norm{\Lambda^kM}_v=\prod_{j=1}^ks_j^{(v)}(M),
		\]
		because all minors of $A$ and $B$ lie in $\OO_{K_v}$. Lemma~\ref{lem:weyl} with $a_j=s_j^{(v)}(M')$, $b_j=s_j^{(v)}(M)$ ($j\le r'$), followed by adding the nonnegative terms $s_j^{(v)}(M)^\lambda$ for $r'<j\le r$, gives $P_{\lambda,v}(M')\le P_{\lambda,v}(M)$.
		
		For \ref{2pt:v}, choose an $r\times r$ submatrix $M_{I,J}$ with $\mu\coloneqq\det M_{I,J}\ne0$. At each $v\in M_K^0$, the arithmetic--geometric mean inequality and \cref{eq:snf-minors} give
		\[
		\frac1r\sum_{j=1}^rs_j^{(v)}(M)^\lambda\ge\Bigl(\prod_{j=1}^rs_j^{(v)}(M)\Bigr)^{\lambda/r}=\norm{\Lambda^rM}_v^{\lambda/r}\ge\abs\mu_v^{\lambda/r},
		\]
		that is, $H(M)-P_{\lambda,v}(M)\le-\frac\lambda r\log\abs\mu_v$. Multiplying by $w_v$, summing over $v\in M_K^0$ and applying \cref{eq:product-formula} to $\mu$, we obtain
		\[
		\sum_{v\in M_K^0}w_v\bigl(H(M)-P_{\lambda,v}(M)\bigr)\le\frac\lambda r\sum_{v\in M_K^\infty}w_v\log\abs\mu_v.
		\]
		At each $v\in M_K^\infty$, interlacing of singular values for submatrices gives
		\[
		\abs\mu_v=\prod_{j=1}^r\sigma_j^{(v)}(M_{I,J})\le\prod_{j=1}^r\sigma_j^{(v)}(M)\le\norm M_{v,\op}^r,
		\]
		so \cref{eq:2pt-adelic} holds.
	\end{proof}
	
	\begin{remark}[The limit $\lambda\to0^+$]\label{rem:det}
		As $\lambda\to0^+$, $\lambda^{-1}\bigl(H(M)-P_{\lambda,v}(M)\bigr)\to-\frac1r\sum_j\log s_j^{(v)}(M)=-\frac1r\log\norm{\Lambda^rM}_v$. Since only finitely many local losses are nonzero, dividing \cref{eq:2pt-adelic} by $\lambda$ and letting $\lambda\to0^+$ gives the determinant-level inequality
		\begin{equation}\label{eq:det-adelic}
			\sum_{v\in M_K^0}w_v\Bigl(-\frac1r\log\norm{\Lambda^rM}_v\Bigr)\le\frac1r\sum_{v\in M_K^\infty}w_v\sum_{j=1}^r\log\sigma_j^{(v)}(M).
		\end{equation}
		For square nonsingular $M$ both sides equal $\frac1r\sum_{v\mid\infty}w_v\log\abs{\det M}_v$: \cref{eq:det-adelic} is then the product formula for $\det M$,
		\begin{equation}\label{eq:det-product}
			\sum_{v\in M_K^0}w_v\bigl(-\log\abs{\det M}_v\bigr)=\sum_{v\in M_K^\infty}w_v\log\abs{\det M}_v\qquad(M\in \mathrm{M}_r(\OO_K),\ \det M\ne0),
		\end{equation}
		every term on the left being nonnegative. This is the form in which the comparison theorem is used in \cref{sec:split,sec:inert}. For $\lambda>0$, however, $P_{\lambda,v}$ has the decisive advantage of being exponentially additive on direct sums (property~\ref{2pt:iii}), which is essential when combining summands or passing to higher-order tensors.
	\end{remark}
	
	\subsection{The cut-integrated adelic comparison theorem}
	
	We now combine the Crofton geometry of \cref{sec:planar} with \cref{thm:2pt-adelic}. Let $S\subset\RR^2$ be finite with $\Delta(S)>0$, and let $\Omega_S$ be the set of $(\theta,a)\in[0,\pi)\times\RR$ such that $\ell_{\theta,a}$ avoids $S$ and separates two of its points; by Proposition~\ref{prop:crofton}, $\frac12\iint_{\Omega_S}da\,d\theta=\Delta(S)$. Let $T\in\bigotimes_{x\in S}\OO_K^{d_x}$ be a nonzero integral placed tensor. For $(\theta,a)\in\Omega_S$, the flattening $\Flat_{\theta,a}(T)$ is a nonzero matrix over $\OO_K$ (with respect to the product bases), determined by the bipartition $A_{\theta,a}\sqcup B_{\theta,a}$; only finitely many bipartitions occur. Define
	\[
	P^{\mathrm{cut}}_{\lambda,v}(T)\coloneqq\frac12\iint_{\Omega_S}P_{\lambda,v}\bigl(\Flat_{\theta,a}(T)\bigr)\,da\,d\theta,
	\]
	\[
	h^{\mathrm{cut}}_\infty(T)\coloneqq\frac12\iint_{\Omega_S}\sum_{v\in M_K^\infty}w_v\log\norm{\Flat_{\theta,a}(T)}_{v,\op}\,da\,d\theta,
	\]
	and recall the definition \eqref{eq:H_cut}, which may be written in our current notation as  $H_{\mathrm{cut}}(T)=\frac12\iint_{\Omega_S}\log\rk\Flat_{\theta,a}(T)\,da\,d\theta$. For $v\in M_K^\infty$, $\norm T_{v,\,\Fr}$ denotes the Euclidean norm of the coordinate vector of $T$ at $v$.
	
	The following is our cut-integrated adelic comparison theorem.
	\begin{theorem}\label{thm:cut-adelic}
		Let $K$ be a number field,  $S\subset\RR^2$ a finite set with $\Delta(S)>0$, and $\lambda>0$. On nonzero integral placed tensors $T$ on $S$ over $\OO_K$:
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item\label{cut:i} \emph{Normalisation:} if $Y=\bigotimes_\nu D_{I_\nu}(d_\nu)$ is a product of shared-index diagonal tensors, then $P^{\mathrm{cut}}_{\lambda,v}(Y)=H_{\mathrm{cut}}(Y)=w(Y)$ for every $v\in M_K^0$.
			\item\label{cut:iii} \emph{Tensor products:} $P^{\mathrm{cut}}_{\lambda,v}(T_1\otimes T_2)=P^{\mathrm{cut}}_{\lambda,v}(T_1)+P^{\mathrm{cut}}_{\lambda,v}(T_2)$.
			\item\label{cut:ii} \emph{Integral restriction monotonicity:} if $T'=(\bigotimes_xA_x)(T)$ with each $A_x$ a matrix over $\OO_{K_v}$, then $P^{\mathrm{cut}}_{\lambda,v}(T')\le P^{\mathrm{cut}}_{\lambda,v}(T)$.
			\item\label{cut:iv} \emph{Baseline dominance:} $P^{\mathrm{cut}}_{\lambda,v}(T)\le H_{\mathrm{cut}}(T)$, and more precisely the pointwise loss $\delta_{\lambda,v}(\Flat_{\theta,a}T)=\log\rk\Flat_{\theta,a}T-P_{\lambda,v}(\Flat_{\theta,a}T)$ is nonnegative, and vanishes for all but finitely many $v$.
			\item\label{cut:v} \emph{Localised comparison:} for every measurable $\Omega'\subseteq\Omega_S$ and every set $\mathcal V\subseteq M_K^0$,
			\begin{equation}\label{eq:cut-local}
				\begin{split}
					&\frac12\iint_{\Omega'}\sum_{v\in\mathcal V}w_v\,\delta_{\lambda,v}\bigl(\Flat_{\theta,a}T\bigr)\,da\,d\theta\\
					&\qquad\le\frac\lambda2\iint_{\Omega'}\frac1{r_{\theta,a}}\sum_{v\in M_K^\infty}w_v\sum_{j=1}^{r_{\theta,a}}\log\sigma_j^{(v)}\bigl(\Flat_{\theta,a}T\bigr)\,da\,d\theta,
				\end{split}
			\end{equation}
			where $r_{\theta,a}=\rk\Flat_{\theta,a}T$. In particular, taking $\Omega'=\Omega_S$ and $\mathcal V=M_K^0$,
			\begin{equation}\label{eq:cut-adelic}
				\sum_{v\in M_K^0}w_v\bigl(H_{\mathrm{cut}}(T)-P^{\mathrm{cut}}_{\lambda,v}(T)\bigr)\le\lambda\,h^{\mathrm{cut}}_\infty(T)\le\lambda\,\Delta(S)\sum_{v\in M_K^\infty}w_v\log\norm T_{v,\,\Fr}.
			\end{equation}
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		All integrands are constant on each of the finitely many regions of $\Omega_S$ corresponding to a fixed bipartition, so the integrals are finite sums, and the sums over $v$ may be interchanged with the integrals because each flattening has nonzero loss at only finitely many places.
		
		To prove part \ref{cut:i}, note that each flattening of $Y$ is, up to permutations of rows and columns, a Kronecker product of identity matrices and $1\times1$ blocks $(1)$, so all its invariant factors are units and $P_{\lambda,v}=\log\rk$; then Proposition~\ref{prop:crofton} gives $w(Y)$. 
		
		As for part \ref{cut:iii}, $\Flat_{\theta,a}(T_1\otimes T_2)$ is $\Flat_{\theta,a}T_1\otimes\Flat_{\theta,a}T_2$ up to permutation of rows and columns, which does not change invariant factors, and \cref{thm:2pt-adelic} \ref{2pt:iii} applies. 
		
		For \ref{cut:ii}, $\Flat_{\theta,a}(T')=\bigl(\bigotimes_{x\in A}A_x\bigr)\Flat_{\theta,a}(T)\bigl(\bigotimes_{x\in B}A_x\bigr)^{\!\top}$, and the Kronecker products are integral, so \cref{thm:2pt-adelic}\ref{2pt:ii} applies pointwise (if $\Flat T'=0$ the integrand is $-\infty$).

		Part \ref{cut:iv} is \cref{thm:2pt-adelic} \ref{2pt:iv} pointwise. 
		
		For \ref{cut:v}, the first inequality in \cref{eq:2pt-adelic}, applied to $\Flat_{\theta,a}T$, bounds $\sum_{v\in M_K^0}w_v\delta_{\lambda,v}$ pointwise by the integrand on the right of \cref{eq:cut-local}; dropping the nonnegative terms with $v\notin\mathcal V$ and integrating over $\Omega'$ gives \cref{eq:cut-local}. Finally
		\begin{align*}
			\frac1r\sum_j\log\sigma_j&\le\log\norm{\Flat T}_{v,\op}\\
			&\le\log\norm{\Flat T}_{v,\,\Fr}=\log\norm T_{v,\,\Fr},
		\end{align*}
		and the measure of $\Omega_S$ is $2\Delta(S)$.
	\end{proof}
	
	\begin{remark}
		Letting $\lambda\to0^+$ in \cref{eq:cut-local} after division by $\lambda$ gives the \emph{determinant-level ledger}
		\begin{equation}\label{eq:cut-det}
			\begin{split}
				&\frac12\iint_{\Omega'}\sum_{v\in\mathcal V}w_v\Bigl(-\frac1{r_{\theta,a}}\log\norm{\Lambda^{r_{\theta,a}}\Flat_{\theta,a}T}_v\Bigr)\,da\,d\theta\\
				&\qquad\le\frac12\iint_{\Omega'}\frac1{r_{\theta,a}}\sum_{v\in M_K^\infty}w_v\sum_{j}\log\sigma_j^{(v)}\bigl(\Flat_{\theta,a}T\bigr)\,da\,d\theta.
			\end{split}
		\end{equation}
		For $S=\{x,y\}$ and $T$ a square nonsingular matrix, $\Omega_S$ consists of a single bipartition, and \cref{eq:cut-det} with $\mathcal V=M_K^0$ is the product formula \cref{eq:det-product} for $\det T$. The arithmetic applications below use \cref{eq:cut-det} in this form: each is a computation of the local losses $\delta_{\lambda,v}$ of one flattening, followed by the comparison with the archimedean height.
	\end{remark}
	
	\begin{remark}[Cut ranks versus spectral functionals]
		By Example~\ref{ex:cw}, $H_{\mathrm{cut}}$ does not see direct-sum structure, and the same is true of $P^{\mathrm{cut}}_{\lambda,v}$, which is an average of logarithms and hence not additive on direct sums. This is the precise sense in which \cref{thm:cut-adelic} is the flattening layer of the theory. The planar adelic comparison theorem of \cite{OAI2026Adelic,OAI2026Sim}, recalled next, replaces $H_{\mathrm{cut}}$ by a spectral functional $H_S$ and $P^{\mathrm{cut}}_{\lambda,v}$ by local functionals built from simultaneous comparison laws.
	\end{remark}
	
	\subsection{The adelic two-error rank stability bound}
	
	To connect with the two-error approximation framework of \cite[Section~2]{OAI2026ATG}, we prove its adelic analogue over an arbitrary number field. For a square matrix $A\in \mathrm{M}_{r}(K)$ and $v\in M_K^0$ write $\norm A_v\coloneqq\max_{i,j}\abs{A_{ij}}_v$. The following theorem proves the adelic two-error rank stability.
	
	\begin{theorem}\label{thm:adelic-two-error}
		Let $K$ be a number field with a distinguished archimedean place $v_0$. Suppose $M=Z+G\in \mathrm{M}_r(K)$ with $\rk_KZ=k$, and $\iota_{v_0}(M)=I_r-E$ with relative Frobenius error $\varepsilon\coloneqq\norm E_{v_0,\,\Fr}/\sqrt r<\frac12$. Put $s\coloneqq r-\floor{4\varepsilon^2r}\ge1$ and $B_v\coloneqq\max(\norm Z_v,\norm G_v)$ for $v\in M_K^0$. If $k<s$, then
		\begin{equation}\label{eq:adelic-two-error}
			\begin{split}
				(s-k)\sum_{v\in M_K^0}w_v\log\norm G_v^{-1}\le{}&k\sum_{v\in M_K^0}w_v\log B_v+w_{v_0}s\Bigl(\frac12\log\frac rs+\log(1+\varepsilon)\Bigr)\\
				&+\sum_{v\in M_K^\infty\setminus\{v_0\}}w_v\sum_{j=1}^s\log\sigma_j^{(v)}(M).
			\end{split}
		\end{equation}
		In particular, for $K=\QQ$ with $Z\in2^{-b}\ZZ^{r\times r}$ \textup($b\ge0$\textup) and $G\in2^{Q}\ZZ^{r\times r}$ \textup($Q\ge1$\textup),
		\begin{equation}\label{eq:single-flattening-Q}
			\rk Z\ge s\Bigl(1-\frac b{b+Q}-\frac{\frac12\log_2(r/s)+\log_2(1+\varepsilon)}{b+Q}\Bigr).
		\end{equation}
	\end{theorem}
	
	\begin{proof}
		Let $\sigma_1(E)\ge\cdots\ge\sigma_r(E)\ge0$ be the singular values of $E$, and put $t\coloneqq\floor{4\varepsilon^2r}$, so $t<r$ and $s=r-t$. Since $\sum_j\sigma_j(E)^2=\varepsilon^2r$ and $t+1>4\varepsilon^2r$,
		\[
		\sigma_{t+1}(E)^2\le\frac{\varepsilon^2r}{t+1}<\frac14.
		\]
		Let $W\subset\CC^r$ be the $s$-dimensional span of the right singular vectors of $E$ belonging to $\sigma_{t+1}(E),\dots,\sigma_r(E)$. For every unit vector $u\in W$, $\norm{\iota_{v_0}(M)u}_2=\norm{u-Eu}_2\ge1-\sigma_{t+1}(E)>\frac12$, so the Courant--Fischer theorem gives $\sigma_s^{(v_0)}(M)>\frac12$ and hence $\rk_KM\ge s$.
		
		Choose an $s\times s$ submatrix $M_{I,J}$ with $\mu\coloneqq\det M_{I,J}\ne0$, and bound $\abs\mu_v$ at every place.
		\begin{enumerate}[label=\textup{(\arabic*)}]
			\item \emph{$v\in M_K^0$.} Expanding $\det(Z_{I,J}+G_{I,J})$ multilinearly in the columns gives $2^s$ terms, each using $c$ columns of $Z_{I,J}$ and $s-c$ columns of $G_{I,J}$. Terms with $c>k$ vanish because $\rk Z=k$. For $0\le c\le k$ the ultrametric inequality gives
			\[
			\abs{\det(\text{term})}_v\le\norm Z_v^c\norm G_v^{s-c}=\norm Z_v^c\norm G_v^{k-c}\cdot\norm G_v^{s-k}\le B_v^k\norm G_v^{s-k},
			\]
			for each term,  hence $\abs\mu_v\le B_v^k\norm G_v^{s-k}$.
			\item \emph{$v=v_0$.} By the arithmetic--geometric mean inequality on the singular values of $\iota_{v_0}(M_{I,J})$ and $\norm{M_{I,J}}_{v_0,\,\Fr}\le\norm{I_r-E}_{\Fr}\le\sqrt r(1+\varepsilon)$,
			\[
			\abs\mu_{v_0}=\prod_{j=1}^s\sigma_j^{(v_0)}(M_{I,J})\le\Bigl(\frac{\norm{M_{I,J}}_{v_0,\Fr}^2}{s}\Bigr)^{s/2}\le\Bigl(\frac rs\Bigr)^{s/2}(1+\varepsilon)^s.
			\]
			\item \emph{$v\in M_K^\infty\setminus\{v_0\}$.} By interlacing, $\abs\mu_v\le\prod_{j=1}^s\sigma_j^{(v)}(M)$.
		\end{enumerate}
		Inserting these bounds into the product formula $0=\sum_{v\in M_K}w_v\log\abs\mu_v$ and moving the terms $(s-k)\log\norm G_v$ to the left gives \cref{eq:adelic-two-error}. Note that $G\ne0$, since otherwise $\rk M=k<s$.
		
		For $K=\QQ$ we have $M_\QQ^\infty=\{v_0\}$, $w_{v_0}=1$, $\norm G_2\le2^{-Q}$, $B_2\le2^b$, and $\norm G_p,B_p\le1$ for odd $p$. Thus \cref{eq:adelic-two-error} gives $(s-k)Q\log2\le kb\log2+s\bigl(\frac12\log(r/s)+\log(1+\varepsilon)\bigr)$, which rearranges to \cref{eq:single-flattening-Q}. The inequality \cref{eq:single-flattening-Q} holds trivially for $k\ge s$.
	\end{proof}
	
	\subsection{The general planar adelic comparison theorem}
	
	For $\abs S\ge3$, elementary divisors and the Smith normal form are no longer available. The main theorem of \cite{OAI2026Adelic,OAI2026Sim} extends \cref{thm:2pt-adelic} to arbitrary finite placements $S\subset\RR^2$ by replacing Smith normal forms with probability laws of compatible local functionals. We record it here for orientation and for the discussion in \cref{sec:ledger-general,sec:outlook}; unlike the results above, it is quoted without proof. It is not used in Part~II; in Part~III it is the form of the comparison inequality to which the hypotheses refer.
	
	\begin{theorem}[Planar adelic tensor comparison theorem {\cite{OAI2026Adelic,OAI2026Sim}}]\label{thm:planar-adelic}
		Let $K$ be a number field and $S\subset\RR^2$ be a finite set of points with $\Delta(S)>0$. There exist a compatible system of complex planar spectral functionals $H_S=\Delta(S)\log\varphi_S$ as in Definition~\ref{def:spectral} and, for each $v\in M_K^0$ and $\lambda>0$, a local functional $P_{\lambda,v}$ \textup(an expectation over a simultaneous comparison law at $v$\textup) on placed tensors $T\in\bigotimes_{x\in S}\OO_K^{d_x}$ such that:
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item \emph{Scalar normalisation:} $P_{\lambda,v}(\alpha)=\lambda\log\abs\alpha_v$ for $\alpha\in\OO_K\setminus\{0\}$, viewed as a $1\times\cdots\times1$ tensor.
			\item \emph{Tensor and direct-sum calculus:} $\exp\bigl(P_{\lambda,v}/\Delta(S)\bigr)$ is multiplicative on tensor products, and each functional in the support of the comparison law is additive on direct sums.
			\item \emph{Integral restriction monotonicity:} if $T'$ is obtained from $T$ by $\OO_{K_v}$-integral linear maps at each $x\in S$, then $P_{\lambda,v}(T')\le P_{\lambda,v}(T)$.
			\item \emph{Baseline dominance:} $P_{\lambda,v}(T)\le H_S(T)$, so the local loss $\delta_{\lambda,v}(T)\coloneqq H_S(T)-P_{\lambda,v}(T)$ is nonnegative.
			\item \emph{Adelic comparison inequality:} for every nonzero integral placed tensor $T$ on $S$ over $\OO_K$,
			\begin{equation}\label{eq:planar-adelic}
				\sum_{v\in M_K^0}w_v\bigl(H_S(T)-P_{\lambda,v}(T)\bigr)\le\lambda\,h_\infty(T),
			\end{equation}
			where $h_\infty(T)$ is the normalised archimedean logarithmic height of $T$ \textup(bounded by $\sum_{v\mid\infty}w_v\log\norm T_{v,\,\Fr}$ up to explicit dimension factors absorbed into the normalisation\textup).
		\end{enumerate}
	\end{theorem}
	
	The force of \cref{eq:planar-adelic}, and equally of \cref{eq:cut-adelic}, lies in reading it backwards: since every local loss is nonnegative, we may discard all primes except a chosen set $\mathcal P$ and an auxiliary prime $q_0\notin\mathcal P$, obtaining
	\begin{equation}\label{eq:partial-adelic}
		\sum_{p\in\mathcal P}\sum_{v\mid p}w_v\,\delta_{\lambda,v}(T)+\sum_{v\mid q_0}w_v\,\delta_{\lambda,v}(T)\le\lambda\,h_\infty(T).
	\end{equation}
	This is the inequality that \cref{sec:ledger-general} calls the ledger.

	\section{The adelic ledger and its multiplicity parameter}\label{sec:ledger-general}
	
	Both arithmetic halves of this paper are instances of a single inequality, which we now set up with its one free parameter made explicit.
	
	\subsection{The ledger}
	Let $K$ be a number field, $S\subset\RR^2$ finite with $\Delta(S)>0$, $\lambda>0$, and $T$ a nonzero integral placed tensor on $S$ over $\OO_K$. Let $(H,P_{\lambda,v})$ be either the cut-integrated pair $(H_{\mathrm{cut}},P^{\mathrm{cut}}_{\lambda,v})$ of \cref{thm:cut-adelic} or the spectral pair $(H_S,P_{\lambda,v})$ of \cref{thm:planar-adelic}. In both cases the local losses $\delta_{\lambda,v}(T)\coloneqq H(T)-P_{\lambda,v}(T)$ are nonnegative, vanish for all but finitely many $v\in M_K^0$, and satisfy the comparison inequality
	\begin{equation}\label{eq:adelic}
		\sum_{v\in M_K^0}w_v\,\delta_{\lambda,v}(T)\le\lambda\,h_\infty(T),
	\end{equation}
	with $h_\infty(T)=h^{\mathrm{cut}}_\infty(T)$ in the first case, where \cref{eq:cut-adelic} bounds it by $\Delta(S)\sum_{v\mid\infty}w_v\log\norm T_{v,\Fr}$, and the normalised archimedean height in the second. Since every term on the left is nonnegative, \cref{eq:adelic} remains true when the sum is restricted to any set of places; this is \cref{eq:partial-adelic}, and it is the form in which the inequality is used. We call the restricted inequality, read with a particular set of primes on the left, the \emph{ledger} of $T$ at those primes.
	
	\begin{definition}[Reading primes with multiplicity]\label{def:multiplicity}
		Let $\mathcal P$ be a set of rational primes, $\Nrm>0$ a normalisation, $m\ge1$ and $(\epsilon_p)_{p\in\mathcal P}$ nonnegative numbers. We say that $T$ \emph{reads $\mathcal P$ with multiplicity $m$} (relative to $\Nrm$, with errors $\epsilon_p$) if
		\begin{equation}\label{eq:read}
			\frac1{\lambda\,\Nrm}\sum_{v\mid p}w_v\,\delta_{\lambda,v}(T)\;\ge\;m\,\frac{\log p}p-\epsilon_p\qquad(p\in\mathcal P).
		\end{equation}
	\end{definition}
	
	\begin{proposition}[The ledger]\label{prop:ledger}
		If $T$ reads $\mathcal P$ with multiplicity $m$ relative to $\Nrm$ with errors $\epsilon_p$, then
		\begin{equation}\label{eq:ledger-general}
			\sum_{p\in\mathcal P}\frac{\log p}p\;\le\;\frac{h_\infty(T)}{m\,\Nrm}+\frac1m\sum_{p\in\mathcal P}\epsilon_p .
		\end{equation}
	\end{proposition}
	
	\begin{proof}
		Sum \cref{eq:read} over $p\in\mathcal P$, bound the left side by \cref{eq:adelic} restricted to the places above $\mathcal P$, and divide by $m$.
	\end{proof}
	
	The inequality \cref{eq:ledger-general} is the whole arithmetic content of the comparison theorems as used in this paper: the entire difficulty lies in constructing tensors for which the archimedean cost per unit of multiplicity, $h_\infty(T)/(m\Nrm)$, is as small as the sum on the left is expected to be. At multiplicity one, and for an arbitrary Frobenius class of a Galois extension, \cref{eq:ledger-general} is Theorem~1 of Kominers \cite{Kominers2026}: the supply of algebraic integers of height at most $H$ is the archimedean cost, and the bound is $\abs C\log H$ for the mass of the class $C$.
	
	\subsection{The two regimes}
	\emph{Multiplicity one.} In Part~II, $T$ is a matrix, $(H,P_{\lambda,v})$ is the two-point pair of \cref{thm:2pt-adelic}, and the ledger is read in the limit $\lambda\to0^+$, where it is the product formula \cref{eq:det-product} for a determinant (Remark~\ref{rem:det}). The Vandermonde determinant of \cref{sec:split}, with $\Nrm=d_N=\binom{N+1}2$, reads every split prime $p\le N$ with multiplicity $1$, and every ramified prime with multiplicity $\frac12$, up to an error $\epsilon_p\ll\log p/N$, and its archimedean cost is $h_\infty/\Nrm\le\frac12\log N+\frac14\log q+O(1)$; the Galois-graph jet determinant of \cref{sec:inert}, with $\Nrm=\frac12R^2S'$, reads every inert prime in $[C,X]$ with multiplicity $1$ up to $O(\log C)$ in total, at cost $\frac12\log X+\frac14\log q+O(\log X/C+\log C)$. In both cases the left side of \cref{eq:ledger-general} is a sum over \emph{all} primes up to the scale, its expected size is $\frac12\log x$, and the ledger gives it up to $\frac14\log q+O(\log\log x)$: this is Mertens level, and \cref{sec:outlook} shows that it is the limit of what these constructions can give.
	
	\emph{Amplified multiplicity.} In Part~III, $\mathcal P$ is the set of primes of a Frobenius class in a single multiplicative window $(X,q_0X]$, whose expected mass is $\abs G^{-1}\log q_0$, and the tensor is required to read it with multiplicity $m=q_0^k\le X^\eta$ at a cost $h_\infty/\Nrm\le(m/\abs G+A)\log q_0+O(1)$ with $A=\floor{\sqrt{\log m}}$. Then \cref{eq:ledger-general} gives the expected mass plus $O(X^{-\eta}\sqrt{\log X})$, a power saving, and \cref{thm:reduction} converts the power saving into a zero-free half-plane. The requirement is that the cost per unit of multiplicity be $O(\log q_0)$, independent of $X$. Jets, which are how multiplicity is created at the flattening level, cost $\log R\ge\log X$ per unit (\cref{sec:flattening}); the digit construction of \cite{OAI2026ERH} is designed to cost $\log q_0$ per unit, and it leaves the world of matrices to do so (\cref{sec:erh}).
	
	\subsection{Frobenius classes and Galois graphs}\label{sec:frobenius}
	The tensors of both parts acquire their losses from the Frobenius congruence, and it is convenient to set this up once for an abelian extension. Let $q\ge1$, let $\cH\le(\ZZ/q)^\times$ be a subgroup with quotient $G=(\ZZ/q)^\times/\cH$, and let $F\subseteq\QQ(\zeta_q)$ be the fixed field of $\cH$, so that $\Gal(F/\QQ)=G$; for $a\in G$ let $\sigma_a$ be the corresponding automorphism and $\cC_a$ the set of primes $p\nmid q$ with $p\bmod q\in a$. The Dirichlet characters modulo $q$ that are trivial on $\cH$ are the characters of $G$, and orthogonality gives, for $p\nmid q$,
	\begin{equation}\label{eq:orth}
		\mathbf 1_{p\in\cC_a}=\frac1{\abs G}\sum_{\chi\in\widehat G}\overline{\chi(a)}\chi(p).
	\end{equation}
	For a prime $p\in\cC_a$ and every prime $\pp\mid p$ of $\OO_F$, the Frobenius at $\pp$ is $\sigma_a$, so
	\begin{equation}\label{eq:frob}
		z^p\equiv\sigma_a(z)\pmod{p\OO_F}\qquad(z\in\OO_F),
	\end{equation}
	because $p$ is unramified and the congruence holds modulo each $\pp\mid p$. Thus the polynomial $z^p-z'$ vanishes modulo $p$ on the \emph{Galois graph} $\Gamma_a\coloneqq\{(z,\sigma_a(z)):z\in\OO_F\}$, and a tensor built from evaluation on $\Gamma_a$, with the variables $z,z'$ placed at a common site so that the substitution $z^r(z')^s\mapsto z^{r-ph}(z^p-z')^h(z')^s$ is an integral restriction, acquires local losses at exactly the primes of $\cC_a$.
	
	Part~II is the case $q=\abs D$, $\cH=\ker\chi_D$, $\abs G=2$, $F=K=\QQ(\sqrt D)$. The class $a=1$ consists of the split primes, $\Gamma_1$ is the diagonal, and the substitution above with $z'=z$, that is $t^j\mapsto(t^p-t)^{\floor{j/p}}t^{j\bmod p}$, is the column operation of \cref{sec:split}; the class $a=\sigma$ consists of the inert primes, $\Gamma_\sigma=\{(\alpha,\bar\alpha)\}$, and the substitution is the row operation of \cref{sec:inert}. The ramified primes, which belong to no class, are read by the Vandermonde tensor with multiplicity $\frac12$. For a general Frobenius class at multiplicity one these two ingredients are exactly the construction of \cite{Kominers2026}. In Part~III the group $G$ is arbitrary, and the same two ingredients, evaluation on $\Gamma_a$ and co-location of $z$ and $z'$, are what the hypotheses of \cref{sec:ledger} ask of the amplified tensor.

	\part{Multiplicity one: Landau--Siegel zeros}
	
	\section{The Vandermonde tensor and the split primes}\label{sec:split}
	
	The first arithmetic placed tensor is the simplest one an evaluation map can produce. The Vandermonde argument for the split primes of $\ZZ[i]$ is carried out in \cite[\S14.2]{Nelson2026workbook}; here it is run over an arbitrary quadratic field with explicit constants. In \cite{Kominers2026} the split class is treated instead by the jet determinant of \cref{sec:inert} with $\sigma=\mathrm{id}$, at the cost of a $\log\log$ error; the Vandermonde determinant has no jets and loses only $O(1)$. Let $S=\{x,y\}\subset\RR^2$ with $\norm{x-y}_2=1$, so that $\Delta(S)=1$ and $\Omega_S$ consists of a single bipartition: a placed tensor on $S$ over $\OO_K$ is a matrix, and \cref{thm:cut-adelic} reduces to \cref{thm:2pt-adelic}. Given $N+1$ distinct points $y_0,\dots,y_N\in\OO_K$, the \emph{Vandermonde tensor} on $S$ is
	\[
	V\coloneqq\sum_{i=0}^N\sum_{j=0}^Ny_i^{\,j}\;e_i^{(x)}\otimes e_j^{(y)}\in\OO_K^{N+1}\otimes\OO_K^{N+1},
	\]
	the evaluation pairing between the points $y_i$, placed at $x$, and the monomials $t^j$, placed at $y$. Its flattening is the matrix $(y_i^j)_{i,j}$, of rank $N+1$.
	
	Local losses come from integral restrictions that make the tensor divisible. At a prime $p$ that is \emph{not} inert, the Frobenius congruence $y^p\equiv y\pmod\pp$ holds for every prime $\pp\mid p$ of $\OO_K$, so the substitution $t^j\mapsto(t^p-t)^{\floor{j/p}}t^{j\bmod p}$---a restriction by a unitriangular integral matrix at the site $y$---makes the $j$-th column divisible by $\pp^{\floor{j/p}}$. The ledger of \cref{eq:det-product} therefore charges the split and ramified primes against the archimedean size of the $y_i$, and says nothing about the inert primes.
	
	\begin{theorem}[Split-prime ledger]\label{thm:split}
		Let $D,q,\chi$ be as in \emph{\Cref{sec:intro}}. For every integer $N\ge q^{1/2}$,
		\begin{align}\label{eq:split}
			\Spl(N)+\tfrac12\Ram(N)&=\sum_{p\le N}\frac{1+\chi(p)}2\,\frac{\log p}p\le\frac12\log N+\frac14\log q+C_0,
		\end{align}
		where $C_0\coloneqq4\log2+0.39$.
	\end{theorem}
	
	\begin{proof}
		Put
		\[
		\varrho\coloneqq\sqrt{\frac{(N+1)q^{1/2}}2},\qquad B\coloneqq\Bigl\lceil\sqrt{\frac{2(N+1)}{q^{1/2}}}\Bigr\rceil,\qquad A\coloneqq\Bigl\lceil\frac{N+1}B\Bigr\rceil,
		\]
		so that $AB\ge N+1$, $(B-1)\sqrt{q}/2<\varrho$ and $A-1<{(N+1)}/B\le\varrho$. Recall $\OO_K=\ZZ+\ZZ\omega_0$ with $\omega_0={(1+\sqrt D)}/2$ if $D\equiv1\pmod4$ and $\omega_0={\sqrt D}/2$ otherwise. For $0\le a<A$, $0\le b<B$ set
		\[
		y_{a,b}\coloneqq
		\begin{cases}
			\bigl(a-\floor{b/2}\bigr)+b\omega_0=\bigl(a+\tfrac{b\bmod2}2\bigr)+b\,\tfrac{\sqrt D}2 & \text{if }D\equiv1\pmod4,\\[3pt]
			a+b\omega_0=a+b\,\tfrac{\sqrt D}2 & \text{if }D\equiv0\pmod4.
		\end{cases}
		\]
		Choose $N+1$ distinct elements $y_0,\dots,y_N$ among the $y_{a,b}$, and let $V\coloneqq(y_i^j)_{0\le i,j\le N}\in \mathrm{M}_{N+1}(\OO_K)$, so that $\det V=\prod_{i<i'}(y_{i'}-y_i)\ne0$ is a product of $d_N\coloneqq {N(N+1)}/2$ differences.
		
		\smallskip\noindent\emph{Archimedean side.} For two points $y=u+v{\sqrt D}/2$, $y'=u'+v'{\sqrt D}/2$ of the box, $\abs{u-u'}\le A-1/2<\varrho+1/2$ and $\abs{v-v'}\sqrt{q}/2<\varrho$. If $D<0$, the single complex place gives $\abs{y'-y}^2<(\varrho+1/2)^2+\varrho^2=2\varrho^2(1+1/{(2\varrho)}+1/{(8\varrho^2)})$. If $D>0$, the two real places (each of weight $1/2$) give $\abs{\Nm(y'-y)}\le\max((\varrho+1/2)^2,\varrho^2)$, which is smaller. Since $2\varrho^2=(N+1)q^{1/2}$, in both cases
		\[
		\sum_{v\mid\infty}w_v\log\abs{y'-y}_v\le\frac12\log N+\frac14\log q+\eta,\qquad\eta\coloneqq\frac12\log\Bigl(\frac{N+1}N\Bigl(1+\frac1{2\varrho}+\frac1{8\varrho^2}\Bigr)\Bigr).
		\]
		As $N\ge2$ and $\varrho\ge\sqrt{(3+\sqrt3)/2}>1.538$, we have $\eta<0.39$. Summing over the $d_N$ pairs,
		\begin{equation}\label{eq:vand-arch}
			\sum_{v\mid\infty}w_v\log\abs{\det V}_v\le d_N\Bigl(\frac12\log N+\frac14\log q+0.39\Bigr).
		\end{equation}
		
		\smallskip\noindent\emph{Non-archimedean side.} Fix $p\le N$ and replace the $j$-th column $(y_i^j)_i$ by $\bigl((y_i^p-y_i)^{\floor{j/p}}y_i^{\,j\bmod p}\bigr)_i$. As $(t^p-t)^{\floor{j/p}}t^{j\bmod p}$ is monic of degree $j$ in $\ZZ[t]$, this is a unitriangular column operation and $\det V$ is unchanged. If $p$ splits, $p\OO_K=\pp_1\pp_2$ with $\OO_K/\pp_k\cong\FF_p$, so $y^p-y\in\pp_k$ for all $y\in\OO_K$; the two places $v_k\mid p$ have weight $1/2$ and uniformiser of absolute value $p^{-1}$, whence $\sum_{v\mid p}w_v(-\log\abs{\det V}_v)\ge\bigl(\sum_{j\le N}\floor{j/p}\bigr)\log p$. If $p$ ramifies, $p\OO_K=\pp^2$ with $\OO_K/\pp\cong\FF_p$, and the only place above $p$ has weight $1$ and uniformiser of absolute value $p^{-1/2}$, whence the same bound with a factor $1/2$. Hence
		\begin{equation}\label{eq:vand-nonarch}
			\sum_{v\in M_K^0}w_v\bigl(-\log\abs{\det V}_v\bigr)\ge\sum_{p\le N}\frac{1+\chi(p)}2\Bigl(\sum_{j=1}^N\Bigl\lfloor\frac jp\Bigr\rfloor\Bigr)\log p.
		\end{equation}
		
		\smallskip\noindent\emph{Comparison.} By \cref{eq:det-product,eq:vand-arch,eq:vand-nonarch}, and since $\sum_{j\le N}\floor{j/p}>{d_N}/p-N$ and $N/d_N=2/{(N+1)}$,
		\[
		\sum_{p\le N}\frac{1+\chi(p)}2\,\frac{\log p}p\le\frac12\log N+\frac14\log q+0.39+\frac{2\vartheta(N)}{N+1},
		\]
		and ${2\vartheta(N)}/{(N+1)}\le4\log2$ by \cref{eq:mertens}.
	\end{proof}
	
	\section{The Galois-graph jet tensor and the inert primes}\label{sec:inert}
	
	At an inert prime $p$ the Frobenius congruence takes the \emph{twisted} form $\alpha^p\equiv\bar\alpha\pmod{p\OO_K}$, so $z^p-z'$ vanishes modulo $p$ on the \emph{Galois graph} $\Gamma\coloneqq\{(\alpha,\bar\alpha):\alpha\in\OO_K\}$. The second arithmetic placed tensor is an evaluation pairing on $\Gamma$, with jets in the first variable. Kominers \cite{Kominers2026} runs the same construction for an arbitrary conjugacy class of an arbitrary Galois extension, with the pairs $(\alpha,\sigma\alpha)$, and \cite[Theorem~4]{Nelson2026notes} proves the same bound with explicit constants over an arbitrary base field; we keep to the quadratic case, with the zero estimate of \cite{green2026siegel} in place of Kominers' Wronskian argument.
	
	Let again $S=\{x,y\}$ with $\Delta(S)=1$. Given integers $P,R,S',J\ge 1$ and integral elements $\alpha_1,\dots,\alpha_P\in\OO_K$, the \emph{Galois-graph jet tensor} on $S$  is
	\[
	T\coloneqq\sum_{\substack{0\le r<R\\0\le s<S'}}\ \sum_{\substack{1\le i\le P\\0\le j<J}}\partial_z^j\bigl(z^r(z')^s\bigr)(\alpha_i,\bar\alpha_i)\;e_{(r,s)}^{(x)}\otimes e_{(i,j)}^{(y)},
	\]
	the monomials $z^r(z')^s$ being placed at $x$ and the jet functionals $F\mapsto\partial_z^jF(\alpha_i,\bar\alpha_i)$ at $y$. Its flattening is the matrix of the evaluation map $\Ev$ defined below.
	
	\begin{remark}[Co-location of the two variables]\label{rem:colocation}
		The two polynomial variables $z$ and $z'$ occupy the \emph{same} site $x$ of $S$, and this is forced. The divisibility at an inert prime comes from the substitution
		\[
		z^r(z')^s\;\longmapsto\;z^{\,r-ph}\,(z^p-z')^h\,(z')^s\qquad(h\ge0),
		\]
		which mixes the two variables, and is a restriction only because a single integral matrix $A_x$ may act on both at once (see \cref{sec:planar}: factors at one point may be mixed freely, factors at distinct points may not). Were $z$ and $z'$ placed at distinct sites, the admissible maps would be of the form $A_{x_1}\otimes A_{x_2}$, acting separately on the $z$- and $z'$-degrees; none of them produces the factor $(z^p-z')^h$, and the inert-prime losses would be invisible to every local functional of the theory. The barrier of Remark~\ref{rem:barrier} is of a different kind: there the variables are co-located, but the degrees are spent symmetrically in $z$ and $z'$, so the archimedean price grows with the number of points rather than with its square root.
	\end{remark}
	
	\begin{remark}[Why multiplicities are needed]\label{rem:barrier}
		The naive analogue of \cref{sec:split} evaluates all monomials $z^a(z')^b$ with $a+b\le L$ at $\binom{L+2}2$ points of the graph. The resulting determinant has total degree $\sim L^3/3$ and $p$-adic valuation $\sim {L^3}/{(3p)}$ at each inert $p\le L$, but the $\asymp L^2$ points occupy a disc of radius $\asymp q^{1/4}L$, and one obtains only $\In(L)\le\log L+\frac14\log q+O(1)$, with leading coefficient $1$ instead of $1/2$. The remedy, due to \cite{openai2026siegel,green2026siegel}, is to use a thin rectangle of exponents ($0\le r<R$, $0\le s<S'$ with $S'\approx R/C$) and to impose vanishing to order $J\approx S'$ in $z$ at each point. Then $RS'$ unknowns are matched by $PJ$ conditions with only $P\approx4R$ points, which fit in a disc of radius $\asymp q^{1/4}R^{1/2}$: the archimedean cost per degree drops to $(\log R)/2$, while the divisibility $\sim r/p$ per row is retained.
	\end{remark}

	We now deal with the inert-prime ledger.
	\begin{theorem}[Inert-prime ledger]\label{thm:inert}
		Let $D,q,\chi$ be as in \emph{\Cref{sec:intro}}. Let $C\ge2$ and $X$ be integers with $X\ge q^{1/2}$ and $X\ge(16C)^2$. Then
		\begin{equation}\label{eq:inert}
			\In(X)\le\frac12\log X+\frac14\log q+\frac3C\log X+\kappa_1\log C,
		\end{equation}
		with an absolute constant $\kappa_1$. In particular, for every integer $X\ge\max(q^{1/2},10^5)$,
		\begin{equation}\label{eq:inert-loglog}
			\In(X)\le\frac12\log X+\frac14\log q+\kappa_2\,\LL(X).
		\end{equation}
	\end{theorem}
	
	Throughout this section $C$ and $X$ are as in \cref{thm:inert}, and
	\[
	R\coloneqq X,\qquad S'=J\coloneqq\floor{X/C},
	\]
	{so that} $ X/{2C}\le J\le X/C<X.$

	The following lemma gives size relationships between several parameters which will appear subsequently.
	\begin{lemma}\label{lem:box}
		Put $N_2\coloneqq\max\bigl(16C,\ceil{2X^{1/2}q^{-1/4}}\bigr)$ and $N_1\coloneqq\ceil{4X/N_2}$. Then
		\begin{enumerate}[label=\textup{(\alph*)}]
			\item $N_1\ge16C$ and $N_2\ge16C$;
			\item $4X\le N_1N_2<8X$;
			\item $N_1+N_2\,q^{1/2}\le H\coloneqq19\,C\,X^{1/2}q^{1/4}$.
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		Let $t\coloneqq2X^{1/2}q^{-1/4}$; then $2\le t\le\ceil t\le 3t/2\le3X^{1/2}$, because $X\ge q^{1/2}$. Also $16C\le X^{1/2}$. Hence $t\le N_2\le3X^{1/2}$, and $N_1\ge4X/N_2\ge 4X^{1/2}/3\ge16C$, which gives (a). Next, $4X\le N_1N_2<4X+N_2\le4X+3X^{1/2}<8X$, which is (b). Finally, $N_1\le4X/t+1=2X^{1/2}q^{1/4}+1\le3X^{1/2}q^{1/4}$, while $N_2q^{1/2}\le\max\bigl(16C\,q^{1/2},3t\,q^{1/2}/2\bigr)\le16C\,X^{1/2}q^{1/4}$, using $q^{1/2}\le X^{1/2}q^{1/4}$ and $3tq^{1/2}/2=3X^{1/2}q^{1/4}$. This gives (c).
	\end{proof}
	
	Let $\mathcal N\coloneqq\{0,\dots,N_1-1\}\times\{0,\dots,N_2-1\}$, $P\coloneqq\abs{\mathcal N}=N_1N_2$, and
	\[
	\alpha_x\coloneqq x_1+x_2\omega_0\in\OO_K\qquad(x=(x_1,x_2)\in\mathcal N).
	\]
	These $P$ elements are pairwise distinct; list them as $\alpha_1,\dots,\alpha_P$ and put $P_i\coloneqq(\alpha_i,\bar\alpha_i)$. Since both conjugates of $\omega_0$ have modulus at most ${(1+q^{1/2})}/2\le q^{1/2}$, Lemma~\ref{lem:box} (c) gives
	\begin{equation}\label{eq:size}
		\abs{\tau(\alpha_i)}\le H 
	\end{equation}
	for both embeddings $\tau\colon K\hookrightarrow\CC$ and all $i$.
	Let $\PRS\subset\OO_K[z,z']$ be the free $\OO_K$-module with basis $z^r(z')^s$, $0\le r<R$, $0\le s<S'$, and consider the $J$-jet evaluation map
	\[
	\Ev\colon\PRS\longrightarrow\OO_K^{PJ},\qquad F\longmapsto\bigl(\partial_z^jF(\alpha_i,\bar\alpha_i)\bigr)_{1\le i\le P,\ 0\le j<J}.
	\]
	
	We prove, as in \cite{green2026siegel,mawia2026siegel,MawiaRelative}, that the evaluation map $\Ev$ is injective on a thin enough rectangle. For this, we need the following version of the Schwarz--Zippel lemma. A more general version is given in \cite[Lemma~4.3]{MawiaRelative}.
	\begin{lemma} \label{lem:grid}
		Let $S_1,S_2\subset\CC$ be finite and nonempty and $G\in\CC[z,z']$ be a nonzero polynomial of total degree $d$. Then $G$ has at most $d\,\abs{S_1}\abs{S_2}/\min(\abs{S_1},\abs{S_2})$ zeros in $S_1\times S_2$.
	\end{lemma}
	
	\begin{proof}
		Write $G=\sum_{j\le e}G_j(z)(z')^j$ with $G_e\ne0$, so $\deg G_e\le d-e$. At most $d-e$ values $x_1\in S_1$ are zeros of $G_e$, and above each there are at most $\abs{S_2}$ zeros of $G$; above every other $x_1$ there are at most $e$. The total is at most $(d-e)\abs{S_2}+e\abs{S_1}\le d\max(\abs{S_1},\abs{S_2})$.
	\end{proof}
	
	The following zero estimate is \cite[Lemma~3.1]{green2026siegel}, in the form given in \cite[Lemma~2.2]{mawia2026siegel}.
	
	\begin{lemma}\label{lem:zero}
		Let $R,S',J\ge1$ be integers and let $P_i=(a_i,b_i)\in\CC^2$, $1\le i\le P$, be points such that
		\begin{enumerate}[label=\textup{(\arabic*)}]
			\item the second coordinates $b_i$ are pairwise distinct, and
			\item every nonzero $F\in\CC[z,z']$ vanishes at no more than $J\deg F$ of the points $P_i$.
		\end{enumerate}
		If $PJ>2RS'+J(R+S')$, then no nonzero $F\in\CC[z,z']$ with $\deg_zF<R$ and $\deg_{z'}F<S'$ satisfies $\partial_z^jF(P_i)=0$ for all $1\le i\le P$ and $0\le j<J$.
	\end{lemma}
	
	\begin{remark}
		The shape of the condition can be understood as follows. After removing factors $z'-b_i$, the hypothesis says that the curve $F=0$ meets each line $z'=b_i$ at $P_i$ with multiplicity at least $J$. For an irreducible factor $G$ of bidegree $(a,b)$, an intersection multiplicity $e$ with a horizontal line at a point forces intersection multiplicity at least $e-1$ of $G$ with $\partial_zG$ there; by B\'ezout on $\mathbb P^1\times\mathbb P^1$ the latter total at most $2ab$, while by (2) the curve $G=0$ contains at most $J(a+b)$ of the points. Summing over the factors of $F$ with multiplicity gives $PJ\le J(R+S')+2RS'$.
	\end{remark}
	
	\begin{lemma}\label{lem:inj}
		The map $\Ev$ is injective.
	\end{lemma}
	
	\begin{proof}
		Fix an embedding $K\hookrightarrow\CC$ and apply Lemma~\ref{lem:zero} to the points $P_i=(\alpha_i,\bar\alpha_i)$. Condition (1) holds because $\alpha\mapsto\bar\alpha$ is injective. For (2), the linear map $\Phi(x_1,x_2)=(x_1+x_2\omega_0,\,x_1+x_2\bar\omega_0)$ is invertible since $\omega_0\ne\bar\omega_0$, so for nonzero $F$ the polynomial $F\circ\Phi$ is nonzero of total degree $\deg F$. By Lemma~\ref{lem:grid} on $\mathcal N$ and Lemma~\ref{lem:box},
		\[
		\#\{i:F(P_i)=0\}\le\frac P{\min(N_1,N_2)}\deg F\le\frac{8X}{16C}\deg F=\frac X{2C}\deg F\le J\deg F.
		\]
		Finally $PJ\ge4XJ>3XJ+J^2=2RS'+J(R+S')$, because $J<X$.
	\end{proof}

	Our final lemma is \cite[Lemma~4.5]{MawiaRelative}, which we reproduce here for easy reference.
	\begin{lemma}\label{lem:frob}
		Let $p$ be a prime inert in $K$ and $\psi_p(z,z')\coloneqq z^p-z'$. For all integers $h,j\ge0$, all $Q\in\OO_K[z,z']$ and all $\alpha\in\OO_K$,
		\[
		\partial_z^j\bigl(\psi_p^hQ\bigr)(\alpha,\bar\alpha)\in p^h\OO_K.
		\]
	\end{lemma}
	
	\begin{proof}
		Since $p$ is inert, $\OO_K/p\OO_K\cong\FF_{p^2}$ and the nontrivial automorphism of $K$ induces the Frobenius $u\mapsto u^p$ on it; thus $\psi_p(\alpha,\bar\alpha)\in p\OO_K$. For $j\ge1$, $\partial_z^j\psi_p=p(p-1)\cdots(p-j+1)z^{p-j}$ (or $0$) has all coefficients divisible by $p$. By the Leibniz rule, $\partial_z^j(\psi_p^hQ)$ is a $\ZZ$-linear combination of products of $h$ factors $\partial_z^{j_m}\psi_p$ and one factor $\partial_z^{j_0}Q$, and each such product lies in $p^h\OO_K$ at $(\alpha,\bar\alpha)$.
	\end{proof}
	
	\subsection{Proof of \cref{thm:inert}}
	
	By Lemma~\ref{lem:inj}, the $RS'\times PJ$ matrix of $\Ev$ has rank $RS'$. Choose a nonsingular $RS'\times RS'$ submatrix $M\in \mathrm{M}_{RS'}(\OO_K)$, with rows indexed by the monomials $z^r(z')^s$, and put $\Delta\coloneqq\det M\in\OO_K\setminus\{0\}$. We apply \cref{eq:det-product} to $M$.
	
	\smallskip\noindent\emph{Non-archimedean side.} Fix an inert prime $p\le X$ and put $h_{r,s}\coloneqq\min(\floor{r/p},S'-1-s)$. The polynomial
	\[
	\widetilde F_{r,s}\coloneqq z^{r-ph_{r,s}}\,\psi_p^{h_{r,s}}\,(z')^s=\sum_{i=0}^{h_{r,s}}(-1)^i\binom{h_{r,s}}iz^{r-pi}(z')^{s+i}
	\]
	lies in $\PRS$ and equals $z^r(z')^s$ plus monomials of smaller $z$-degree. Replacing the row of $z^r(z')^s$ by that of $\widetilde F_{r,s}$ is therefore a unitriangular row operation over $\ZZ$, and by Lemma~\ref{lem:frob} the new row is divisible by $p^{h_{r,s}}$. Hence $\Delta\in p^{\sum_{r,s}h_{r,s}}\OO_K$. The place $v\mid p$ has $w_v=1$ and $\abs p_v=p^{-1}$, so, discarding the remaining places and the inert primes $p<C$,
	\begin{equation}\label{eq:padic}
		\sum_{v\in M_K^0}w_v\bigl(-\log\abs\Delta_v\bigr)\ge\sum_{\substack{C\le p\le X\\\chi(p)=-1}}\log p\sum_{\substack{0\le r<R\\0\le s<S'}}\min\Bigl(\Bigl\lfloor\frac rp\Bigr\rfloor,S'-1-s\Bigr).
	\end{equation}
	For an integer $k\ge0$ we have $\sum_{0\le s<S'}\min(k,S'-1-s)\ge S'k-k^2$. With $k=\floor{r/p}\in( r/p-1, r/p]$ and summing over $r$,
	\[
	\sum_{r,s}\min\Bigl(\Bigl\lfloor\frac rp\Bigr\rfloor,S'-1-s\Bigr)\ge\sum_{0\le r<R}\Bigl(\frac{rS'}p-S'-\frac{r^2}{p^2}\Bigr)\ge\frac{R^2S'}{2p}-\frac{RS'}{2p}-RS'-\frac{R^3}{3p^2}.
	\]
	Insert this into \cref{eq:padic}. By \cref{eq:mertens} and $R=X$, we have 
	\begin{equation*}
		\frac{RS'}2\sum_{p\le X}\frac{\log p}p\le\frac{RS'}2(\log X+E_0)\ll R^2S'
	\end{equation*}
	and $RS'\,\vartheta(X)\le(2\log2)R^2S'$. Moreover $\sum_{m\ge C}{(\log m)}/{m^2}\le {(2(1+\log C))}/C$ and $R/S'\le2C$, so $({R^3}/3)\sum_{p\ge C}{(\log p)}/{p^2}\le 4(1+\log C)R^2S'/3$. Therefore
	\begin{equation}\label{eq:padic-final}
		\sum_{v\in M_K^0}w_v\bigl(-\log\abs\Delta_v\bigr)\ge\frac{R^2S'}2\Bigl(\sum_{\substack{C\le p\le X\\\chi(p)=-1}}\frac{\log p}p-O(\log C)\Bigr).
	\end{equation}
	
	\smallskip\noindent\emph{Archimedean side.} Let $\tau\colon K\hookrightarrow\CC$. The entries of the row of $\tau(M)$ indexed by $(r,s)$ are of the form $r(r-1)\cdots(r-j+1)\,\tau(\alpha_i)^{r-j}\tau(\bar\alpha_i)^s$ with $j<J$, hence of modulus at most $R^JH^{r+s}$ by \cref{eq:size} (note $H\ge1$). By Hadamard's inequality and $\sum_{r,s}(r+s)\le\frac12RS'(R+S')$,
	\[
	\log\abs{\det\tau(M)}\le\tfrac12RS'(R+S')\log H+JRS'\log R+\tfrac12RS'\log(RS').
	\]
	Since $\sum_{v\mid\infty}w_v\log\abs\Delta_v=(1/2)\sum_\tau\log\abs{\tau(\Delta)}$, the same bound holds for $\sum_{v\mid\infty}w_v\log\abs\Delta_v$.
	
	\smallskip\noindent\emph{Comparison.} By \cref{eq:det-product,eq:padic-final} and the last display, after dividing by $\frac12R^2S'$,
	\[
	\sum_{\substack{C\le p\le X\\\chi(p)=-1}}\frac{\log p}p\le\Bigl(1+\frac {S'}R\Bigr)\log H+\frac{2J}R\log R+\frac{\log(RS')}R+O(\log C).
	\]
	We look at the terms on the right hand side one by one. By Lemma~\ref{lem:box} (c), we have $\log H=(1/2)\log X+(1/4)\log q+\log(19C)$, and we have $S'/R=J/R\le1/C$,  $(1/4)\log q\le (1/2)\log X$, and $\log(RS')/R\le2(\log X)/X\le1$, so the right-hand side is at most $(1/2)\log X+(1/4)\log q+(3/C)\log X+O(\log C)$. The inert primes $p<C$ contribute at most $\log C+E_0$ by \cref{eq:mertens}. This proves \cref{eq:inert}.
	
	For \cref{eq:inert-loglog}, let $X\ge\max(q^{1/2},10^5)$ and $C\coloneqq\floor{\log X}\ge11$. Then $X\ge256(\log X)^2\ge(16C)^2$ (the function $X-256(\log X)^2$ is positive and increasing for $X\ge10^5$), $(3/C)\log X\le6$, and $\log C\le\LL(X)$. \qed
	
	\section{Proof of the two-sided inequality}\label{sec:two-sided}
	
	Having proved the upper bound in \Cref{sec:inert}, we now come to the two-sided inequality given in \Cref{thm:two-sided}.
	\begin{lemma}\label{lem:ram}
		For every fundamental discriminant $D$ with $q=\abs D\ge3$, $\sum_{p\mid D} {(\log p)}/p\le\log(1+\log q)+E_0+1$.
	\end{lemma}
	
	\begin{proof}
		Let $y\coloneqq1+\log q$. The primes $p\le y$ contribute at most $\log y+E_0$ by \cref{eq:mertens}, and the primes $p\mid D$ with $p>y$ contribute at most $y^{-1}\sum_{p\mid D}\log p\le y^{-1}{\log q}\le1$.
	\end{proof}
	
	\begin{proof}[Proof of \cref{thm:two-sided}]
		Write $T(x)\coloneqq\sum_{p\le x} {(\log p)}/p$, so that $T=\Spl+\In+\Ram$ and $S_\chi=\Spl-\In$, whence
		\begin{equation}\label{eq:identities}
			S_\chi=2\bigl(\Spl+\tfrac12\Ram\bigr)-T=T-\Ram-2\In.
		\end{equation}
		Let $x_1\coloneqq\max(q^{1/2},10^5)+1$.
		
		\emph{The range $x<x_1$.} Here $\abs{S_\chi(x)}\le T(x)\le\log x_1+E_0\le (1/2)\log q+13+E_0$, which gives \cref{eq:two-sided}.
		
		\emph{The range $x\ge x_1$.} Let $X\coloneqq\floor x\ge\max(q^{1/2},10^5)$; all sums at $x$ equal those at $X$, and $\log x-1\le\log X\le\log x$. By \cref{eq:identities}, \cref{thm:split} and \cref{eq:mertens},
		\[
		S_\chi(x)\le2\Bigl(\frac12\log X+\frac14\log q+C_0\Bigr)-\log X+E_0=\frac12\log q+2C_0+E_0,
		\]
		and by \cref{eq:identities}, \cref{eq:inert-loglog} and \cref{eq:mertens},
		\[
		S_\chi(x)\ge\log X-E_0-\Ram(X)-\log X-\frac12\log q-2\kappa_2\LL(X)\ge-\frac12\log q-O\bigl(\LL(x)\bigr),
		\]
		where $\Ram(X)\le\log(1+\log q)+E_0+1\ll\LL(x)$ by Lemma~\ref{lem:ram} and $q\le x^2$. This proves \ref{ts:i}.
		
		\emph{Part \ref{ts:ii}.} By \cref{eq:identities}, $\Spl=(1/2)(T+S_\chi-\Ram)$ and $\In=(1/2)(T-S_\chi-\Ram)$. For $x\ge q^{1/2}$ we have $T(x)=\log x+O(1)$, $0\le\Ram(x)\ll\LL(x)$ and $\abs{S_\chi(x)}\le\frac12\log q+O(\LL(x))$ by \ref{ts:i}, which gives \cref{eq:asymptotic} after enlarging $\kappa$.
	\end{proof}
	
	\section{The logarithmic derivative and real zeros}\label{sec:exclusion}
	
	\begin{proof}[Proof of \cref{thm:logder}]
		Let $\sigma=1+\delta$ with $0<\delta\le\frac12$. For such $\sigma$,
		\[
		\frac{L'}{L}(\sigma,\chi)=-\sum_p\frac{\chi(p)\log p}{p^\sigma}-\sum_p\sum_{k\ge2}\frac{\chi(p)^k\log p}{p^{k\sigma}},
		\]
		and the double sum is bounded in absolute value by $B_0\coloneqq\sum_p {(\log p)}/{p(p-1)}<1$. Since $S_\chi(x)=O(\log x)$, partial summation gives
		\begin{equation}\label{eq:ps}
			\sum_p\frac{\chi(p)\log p}{p^\sigma}=\int_1^\infty x^{-\delta}\,dS_\chi(x)=\delta\int_1^\infty S_\chi(x)\,x^{-1-\delta}\,dx.
		\end{equation}
		By \cref{thm:two-sided}~\ref{ts:i} and $\delta\int_1^\infty x^{-1-\delta}\,dx=1$, the right-hand side of \cref{eq:ps} is at most $\frac12\log q+\kappa$, which gives the lower bound for $L'/L$. For the upper bound we need
		\[
		\begin{aligned}
			\delta\int_1^\infty\log(1+\log x)\,x^{-1-\delta}\,dx&=\int_0^\infty\log\Bigl(1+\frac u\delta\Bigr)e^{-u}\,du\\
			&\le\log\Bigl(1+\frac1\delta\Bigr)+\int_0^\infty\log(1+u)\,e^{-u}\,du\le\log\frac1\delta+2,
		\end{aligned}
		\]
		where we substituted $u=\delta\log x$ and used $1+u/\delta\le(1+1/\delta)(1+u)$. Hence the right-hand side of \cref{eq:ps} is at least $-(1/2)\log q-\kappa(3+\log (1/\delta))$, and the upper bound for $L'/L$ follows. Finally, $L(s,\chi)$ and $L'(s,\chi)$ are continuous on $[1,3/2]$ and $L(1,\chi)\ne0$, so the lower bound extends to $\sigma=1$.
	\end{proof}
	
	We now recall the partial-fraction formula for $L'/L$; see \cite[Chapter~12]{Davenport}. Let $\chi$ be a primitive character modulo $q\ge3$ and $\mathfrak a\in\{0,1\}$ with $\chi(-1)=(-1)^{\mathfrak a}$. For real $\sigma>1$,
	\begin{equation}\label{eq:hadamard}
		\frac{L'}{L}(\sigma,\chi)=-\frac12\log\frac q\pi-\frac12\,\frac{\Gamma'}\Gamma\Bigl(\frac{\sigma+\mathfrak a}2\Bigr)+\sum_\rho\re\frac1{\sigma-\rho},
	\end{equation}
	the sum being over the nontrivial zeros $\rho$ of $L(s,\chi)$, and every term $\re 1/{(\sigma-\rho)}$ is positive. For $1<\sigma\le 3/2$ the argument ${(\sigma+\mathfrak a)}/2$ lies in $(1/2,5/4]$, where $\Gamma'/\Gamma$ is negative. Hence, if $\beta\in(0,1)$ is a real zero of $L(s,\chi)$, then
	\begin{equation}\label{eq:one-zero}
		\frac1{\sigma-\beta}\le \frac{L'}{L}(\sigma,\chi)+\frac12\log q\qquad(1<\sigma\le\tfrac32).
	\end{equation}
	
	\begin{proof}[Proof of \cref{thm:exclusion}]
		Let $\beta=1-\eta\in(0,1)$ be a real zero, write $\ell\coloneqq\log q\ge\log3$, and take $\sigma=1+\delta$ with $\delta\coloneqq 1/{2\ell^2}<1/2$. By \cref{eq:one-zero} and the upper bound of \cref{thm:logder},
		\[
		\frac1{\delta+\eta}\le\ell+\kappa'\bigl(1+\log(2\ell^2)\bigr)\le\ell+E,\qquad E\coloneqq3\kappa'\LL(q).
		\]
		Therefore $\delta+\eta\ge1/{(\ell+E)}\ge 1/\ell- E/{\ell^2}$, that is,
		\[
		1-\beta=\eta\ge\frac1\ell-\frac{E+1/2}{\ell^2},
		\]
		which is \cref{eq:exclusion} with $\kappa''=3\kappa'+1$.
		
		Since $\LL(q)/\log q\to0$, the first consequence is immediate, with $q_1(\varepsilon)$ determined by $\kappa''\LL(q)\le\varepsilon\log q$. For the second, \cref{eq:exclusion} gives $1-\beta\ge 1/{2\log q}$ for $q\ge q_1(1/2)$, and for the finitely many $q<q_1(1/2)$ the classical effective bound $1-\beta\gg q^{-1/2}(\log q)^{-2}$ (which follows from $L(1,\chi)\gg q^{-1/2}$ and the mean value theorem; see \cite[Chapter~14]{Davenport}) gives $1-\beta\ge c/\log q$.
	\end{proof}
	
	\begin{remark}[What is used]
		The proof of \cref{thm:exclusion} uses the product formula for two determinants over $\OO_K$ (\cref{thm:split,thm:inert}); the zero estimate Lemma~\ref{lem:zero}; the elementary estimates \cref{eq:mertens} over $\QQ$; and the formula \cref{eq:hadamard}, only through the positivity of its terms. The split-prime bound is not needed for \cref{thm:exclusion}; it supplies the upper half of \cref{thm:two-sided} and the lower bound $L'/L(1,\chi)\ge-(1/2)\log q-\kappa'$ of \cref{thm:logder}, which by \cref{eq:hadamard} is the statement that $\sum_\rho\re 1/{(1-\rho)}$ is bounded below, and is therefore classical; the point is that it is obtained here without analytic continuation.
	\end{remark}
	
	\begin{remark}[The size of the constants]
		By \cref{eq:hadamard}, \cref{thm:logder} is equivalent to $\sum_\rho\re\frac1{\sigma-\rho}\le\log q+O(1+\log\frac1{\sigma-1})$. Under the Riemann hypothesis for $L(s,\chi)$ this sum is $\frac12\log q+O(\log\log q)$ for $\sigma$ close to $1$, so the term $\frac12\log q$ in \cref{eq:two-sided}, which comes from the factor $q^{1/4}$ in the size of the evaluation points, is the only loss; it is what limits \cref{eq:exclusion} to the scale $1/\log q$.
	\end{remark}
	\section{The limits of the flattening layer}\label{sec:outlook}
	
	We close Part~II by recording what the argument uses, why nothing stronger comes out of the two constructions, and where higher-order ATG would have to enter to go further.
	
	\subsection{What was used}
	\Cref{thm:two-sided} and \cref{thm:exclusion} rest on the cut-integrated comparison theorem (\cref{thm:cut-adelic}), applied at the determinant level to one flattening of each of two arithmetic placed tensors. The rest is the zero estimate Lemma~\ref{lem:zero}, the elementary estimates \cref{eq:mertens}, and the positivity of the terms of \cref{eq:hadamard}. The planar spectral functionals of Definition~\ref{def:spectral} and the planar comparison theorem (\cref{thm:planar-adelic}) are not used. The split-prime ledger is not needed for \cref{thm:exclusion}. It supplies the upper half of \cref{thm:two-sided} and the lower bound $L'(1,\chi)/L(1,\chi)\ge-\frac12\log q-\kappa'$, which is classical via \cref{eq:hadamard} but is obtained here without analytic continuation.
	
	\subsection{Only the product formula is used}
	The applications use \cref{thm:2pt-adelic} only in its limit $\lambda\to0^+$, the product formula \cref{eq:det-product}. This is not a choice of convenience: at the two-point level the limit is the strongest form of the inequality.
	
	\begin{proposition}\label{prop:jensen}
		Let $M\in\mathrm M_{m\times n}(\OO_K)$ be nonzero of rank $r$. For every $\lambda>0$ and $v\in M_K^0$,
		\[
		\frac{\delta_{\lambda,v}(M)}\lambda\;\le\;-\frac1r\log\norm{\Lambda^rM}_v=\lim_{\lambda'\to0^+}\frac{\delta_{\lambda',v}(M)}{\lambda'},
		\]
		and the right side of \cref{eq:2pt-adelic} divided by $\lambda$ does not depend on $\lambda$. Hence for every set $\mathcal V\subseteq M_K^0$ the lower bound for $\sum_{v\in\mathcal V}w_v\delta_{\lambda,v}(M)/\lambda$ obtainable from \cref{eq:2pt-adelic} is at most the one obtainable from \cref{eq:det-adelic}, and for square nonsingular $M$ both are the product formula for $\det M$. Moreover, for a direct sum $M=M_1\oplus M_2$ of square nonsingular matrices, \cref{eq:det-product} for $M$ is the sum of \cref{eq:det-product} for $M_1$ and for $M_2$.
	\end{proposition}
	
	\begin{proof}
		With $s_j=s_j^{(v)}(M)$, the arithmetic--geometric mean inequality gives $\frac1r\sum_js_j^\lambda\ge\bigl(\prod_js_j\bigr)^{\lambda/r}$, that is, $P_{\lambda,v}(M)\ge\log r+\frac\lambda r\sum_j\log s_j$, which is the inequality; the limit is Remark~\ref{rem:det}, and $\prod_js_j=\norm{\Lambda^rM}_v$ by \cref{eq:snf-minors}. The right side of \cref{eq:2pt-adelic} is $\lambda$ times a quantity independent of $\lambda$. The last assertion is $\det(M_1\oplus M_2)=\det M_1\det M_2$.
	\end{proof}
	
	Thus, within matrices, the exponential additivity of $\Phi_{\lambda,v}$ on direct sums (\cref{thm:2pt-adelic}\ref{2pt:iii}) and the Crofton average over cuts (\cref{thm:cut-adelic}) add no arithmetic information to the product formula applied to the determinants of the flattenings. The flattening layer of ATG is, at the level of consequences, a language for organising determinant arguments; its geometric features---the half-perimeter, the direct-sum calculus, the simultaneous comparison laws---acquire arithmetic force only for $\abs S\ge3$, where the spectral functionals $H_S$ separate tensors that every flattening sees as equal (Example~\ref{ex:cw}).
	
	\subsection{Where the loss is}
	By \cref{eq:hadamard}, \cref{thm:logder} is equivalent to $\sum_\rho\re\frac1{\sigma-\rho}\le\log q+O(1+\log\frac1{\sigma-1})$. Under the Riemann hypothesis for $L(s,\chi)$ this sum is $\frac12\log q+O(\log\log q)$ for $\sigma$ near $1$. The only loss in \cref{eq:two-sided} is therefore the term $\frac12\log q$. In both tensors it comes from the archimedean height: the evaluation points fill a region of area $\asymp(\text{number of points})\cdot q^{1/2}$, because $\OO_K$ has covolume $\asymp q^{1/2}$, so their conjugates have size $\gg q^{1/4}$ times the square root of the number of points. This loss is what limits \cref{eq:exclusion} to the scale $1/\log q$. A zero-free region of length $\gg(\log\log q)/\log q$ for real zeros would follow from any version of \cref{thm:inert} in which $\frac14\log q$ is replaced by $(\frac14-\epsilon)\log q$.
	
	\subsection{Why the jet construction stops at Mertens level}\label{sec:flattening}
	The Galois-graph jet tensor of \cref{sec:inert} realises multiplicity through jets: monomials $z^r(z')^s$ with $r<R$, $s<S'$ are evaluated with $J$-jets in $z$ at $P\approx4R$ points of $\Gamma$, with $S'=J=\floor{R/C}$. Its ledger is \cref{eq:inert}, and the optimal choice $C\asymp\log R$ leaves an error $O(\log\log R)$. We explain why no choice of parameters turns \cref{eq:inert} into a window bound of the form \cref{eq:intro-window}, i.e.\ why this construction has amplification exponent $\eta=0$ in the sense of \cref{sec:ledger-general}. We do not claim that every determinant construction is subject to the same obstruction; see \cref{sec:erh} for OpenAI's argument that it is.
	
	\subsubsection*{The two error terms}
	The term $\frac3C\log X$ in \cref{eq:inert} is the cost of the jets: Hadamard's inequality charges $J\log R$ per row for the derivatives, and $S'\log H$ for the $z'$-degrees, against a gain $\frac12R\sum\log p/p$ per row; with $S'=J=R/C$ the ratio is $1/C$. The term $O(\log C)$ comes from two roundings in the non-archimedean count, $\sum_{s<S'}\min(\floor{r/p},S'-1-s)\ge S'\floor{r/p}-\floor{r/p}^2$ and $\floor{r/p}>r/p-1$. The first rounding costs $\frac{R^3}{3p^2}$ per prime, which is negligible for $p\ge C$ but forces the discarding of the primes $p<C$, at a cost $\log C$. The second costs $RS'\log p$ per prime, in total $RS'\,\vartheta(R)\ll R^2S'$, which is $O(1)$ after normalisation. Both are harmless at Mertens level and fatal for a power saving.
	
	\subsubsection*{The window obstruction}
	To obtain a window bound one would keep, on the non-archimedean side, only the primes $p\in(X,q_0X]$. For the divisibility $\floor{r/p}$ to be nonzero for most rows one needs $R\ge Kq_0X$ with $K$ large, and the second rounding then costs $RS'\sum_{X<p\le q_0X}\log p\asymp RS'\,q_0X\asymp R^2S'/K$, so $K\gg X^{\eta}$ is required for a saving $X^{-\eta}$. But the archimedean side is $\frac12\log P+\frac14\log q$ with $P\approx4R\ge4Kq_0X$, so the ledger reads
	\[
	\sum_{\substack{X<p\le q_0X\\\chi(p)=-1}}\frac{\log p}p\le\frac12\log(Kq_0X)+\frac14\log q+\dots,
	\]
	whose right side exceeds the expected $\frac12\log q_0$ by $\frac12\log(KX)$. The primes $p\le X$, whose losses were discarded, are precisely what the archimedean height was paying for. There is no way to recover them: a lower bound for their losses is a lower bound for a prime sum, which the comparison inequality does not provide. So localisation to a window costs $\frac12\log X$, and multiplicity through jets does not help because jets cost $J\log R$ while amplification must cost $m\cdot\frac{\log q_0}{\abs G}$: the ratio of cost to multiplicity must be $O(\log q_0)$, independent of $X$, and for jets it is $\log R\ge\log X$.
	
	This is the exact sense in which the exclusion of Landau--Siegel zeros and the quasi-Riemann hypothesis are separated by amplification. The former is a statement at the scale $1/\log q$ near $s=1$, and the jet construction reaches it with error $O(\log\log x)$ in \cref{eq:inert}. The latter is a statement at a fixed distance from $\re s=1$, equivalent by \cref{thm:reduction} to a power saving in a window, which needs multiplicity whose cost does not grow with the window.
	
	\subsection{The role of $\abs S\ge3$}
	Remark~\ref{rem:colocation} explains why a placement with $z$ and $z'$ at distinct points cannot see inert-prime divisibility through restrictions. Higher-order ATG offers two mechanisms that flattenings lack. One is direct-sum additivity of the spectral functionals (Example~\ref{ex:cw}), which can make a tensor cheap even when every flattening has full rank. The other is the comparison law of \cref{thm:planar-adelic}, which averages local losses over many simultaneous restrictions rather than one cut at a time. A natural question is whether a Galois-graph tensor can be decomposed, over several placed sites, as a restriction of a direct sum of pieces whose archimedean heights are individually smaller than $q^{1/4}$ per point, while each piece retains the inert-prime losses. Such a decomposition would reduce the term $\frac14\log q$ in \cref{thm:inert}. We do not know whether one exists. One could try to formulate an ATG ledger for Landau--Siegel zeros by assuming an exceptional zero and using Deuring--Heilbronn repulsion as analytic input. By \cref{thm:exclusion} such a ledger has no content for large $q$. Any higher-order target must instead be phrased, as \cref{thm:two-sided} is, without reference to an exceptional zero; the amplified ledger of Part~III is such a target. 
	
	\subsection{Field traces}
	In the single-prime formulation of \cite{OAI2026ATG}, one could construct tensors over the Hilbert class field $H_K$ of an imaginary quadratic field $K$, so that $L(1,\chi)$ enters through $[H_K:\QQ]=2h(D)\asymp\sqrt q\,L(1,\chi)$. The degree factor $\sqrt q$ then dominates every height estimate, and the resulting bounds are no better than the trivial $1-\beta\gg q^{-1/2}(\log q)^{-2}$. Working adelically over $K$ itself, with $[K:\QQ]=2$, avoids this, and is what makes the flattening layer sufficient above.

	\part{Amplified multiplicity: a conditional zero-free half-plane}
	
	\section{A zero-free half-plane with one-sided window bounds}\label{sec:reduction}
	
	\subsection{Landau's theorem for Mellin integrals}
	
	The following is standard \cite[Lemma~15.1]{MontVauI}. We state and prove it here since it is used many times.
	\begin{lemma}[Landau]\label{lem:landau}
		Let $g\colon[1,\infty)\to[0,\infty)$ be measurable and bounded on bounded sets, and suppose that $G(w)\coloneqq\int_1^\infty g(X)X^{-w-1}\,dX$ converges for some real $w$. Let $\sigma_c\in[-\infty,\infty)$ be the infimum of the real $w$ for which it converges. Then $G$ converges absolutely and is holomorphic on $\re w>\sigma_c$, is nonnegative on $(\sigma_c,\infty)$, and, if $\sigma_c>-\infty$, has no holomorphic continuation to any neighbourhood of $w=\sigma_c$.
	\end{lemma}
	
	\begin{proof}
		Since $g\ge0$, convergence at a real $w_0$ gives absolute convergence, uniformly on $\re w\ge w_0$, whence the first two assertions. Suppose $G$ continues holomorphically to a disc $\abs{w-\sigma_c}<2\epsilon$. Put $\sigma_1=\sigma_c+\epsilon$; then $G$ is holomorphic in $\abs{w-\sigma_1}<3\epsilon$, and for $\abs{w-\sigma_1}<\epsilon$ it is given by the integral, so $G^{(n)}(\sigma_1)=\int_1^\infty g(X)(-\log X)^nX^{-\sigma_1-1}\,dX$. At the real point $w_1=\sigma_c-\epsilon/2$ the Taylor series converges and all its terms are nonnegative:
		\[
		G(w_1)=\sum_{n\ge0}\frac{(\sigma_1-w_1)^n}{n!}\int_1^\infty g(X)(\log X)^nX^{-\sigma_1-1}\,dX=\int_1^\infty g(X)X^{\sigma_1-w_1}X^{-\sigma_1-1}\,dX
		\]
		by Tonelli. The right side is $\int_1^\infty g(X)X^{-w_1-1}\,dX$, which therefore converges, contradicting $w_1<\sigma_c$.
	\end{proof}
	
	\subsection{The reduction}
	
	Let $q$, $\cH$, $G$ and the classes $\cC_a$ be as in \cref{sec:frobenius}. Fix $q_0\ge2$ and write
	\[
	\cM_a(X)\coloneqq\sum_{\substack{X<p\le q_0X\\p\in\cC_a}}\frac{\log p}p\qquad(X\ge1).
	\]
	The orthogonality relation \cref{eq:orth} will be used throughout.

	\begin{theorem}[One-sided reduction]\label{thm:reduction}
		Let $0<\delta<\frac12$ and $q_0\ge2$. Suppose that for every $a\in G$ there is a constant $C_a$ such that
		\begin{equation}\label{eq:window}
			\cM_a(X)\le\frac{\log q_0}{\abs G}+C_aX^{-\delta}\qquad\text{for all }X\ge1.
		\end{equation}
		Then $L(s,\chi)\ne0$ for $\re s>1-\delta$ and every $\chi\in\widehat G$. In particular $\zeta(s)\ne0$ for $\re s>1-\delta$.
	\end{theorem}
	
	\begin{proof}
		\emph{Step 1: the Mellin transforms.} For $a\in G$ put $g_a(X)\coloneqq\abs G^{-1}\log q_0+C_aX^{-\delta}-\cM_a(X)$, which is nonnegative by \cref{eq:window} and bounded on bounded sets, and $G_a(w)\coloneqq\int_1^\infty g_a(X)X^{-w-1}\,dX$. Since $0\le\cM_a(X)\le\log q_0+2E_0$, the integral converges for $\re w>0$, so $\sigma_c(G_a)\le0$. For $\re w>0$ we compute $\int_1^\infty\cM_a(X)X^{-w-1}\,dX$ by interchanging sum and integral: a prime $p$ contributes $\frac{\log p}p\int_{\max(1,p/q_0)}^pX^{-w-1}\,dX$, which equals $\frac{\log p}p\cdot\frac{q_0^w-1}w\,p^{-w}$ when $p\ge q_0$ and is an entire function of $w$ otherwise. Hence, by \cref{eq:orth},
		\begin{equation}\label{eq:Ga}
			G_a(w)=\frac{\log q_0}{\abs G\,w}+\frac{C_a}{w+\delta}-\frac{q_0^w-1}{w}\cdot\frac1{\abs G}\sum_{\chi\in\widehat G}\overline{\chi(a)}F_\chi(w)+h_a(w),
		\end{equation}
		with $h_a$ entire, first for $\re w>0$ and then, by \cref{eq:F}, as an identity of meromorphic functions on $\re w>-\frac12$. The right side of \cref{eq:Ga} is thus a meromorphic continuation of $G_a$ to $\re w>-\frac12$, whose poles lie among $w=-\delta$, $w=0$ and the points $w=\varrho-1$ with $L(\varrho,\chi)=0$, $\chi\in\widehat G$, $\re\varrho>\frac12$.
		
		\emph{Step 2: the point $w=0$ is regular.} Near $w=0$ we have $F_{\chi_0}(w)=\frac1w+O(1)$, while $F_\chi$ is holomorphic at $0$ for $\chi\ne\chi_0$ because $L(1,\chi)\ne0$. Since $\frac{q_0^w-1}w=\log q_0+O(w)$, the term $-\frac{q_0^w-1}{w}\cdot\frac{F_{\chi_0}(w)}{\abs G}$ equals $-\frac{\log q_0}{\abs G\,w}+O(1)$, which cancels the first term of \cref{eq:Ga}. So $G_a$ is holomorphic at $w=0$.
		
		\emph{Step 3: real zeros.} Suppose some $L(s,\chi)$, $\chi\in\widehat G$, has a real zero $\beta\in(1-\delta,1)$, and let $\beta^*$ be the largest real zero in $(1-\delta,1)$ of any $L(s,\chi)$, $\chi\in\widehat G$; put $m_\chi\coloneqq\ord_{\beta^*}L(\cdot,\chi)\ge0$. Note that $m_{\chi_0}=0$, because $L(s,\chi_0)=\zeta(s)\prod_{p\mid q}(1-p^{-s})$ and $\zeta$ has no real zeros in $(0,1)$. Hence
		\[
		\sum_{a\in G}\Bigl(\sum_{\chi\in\widehat G}\overline{\chi(a)}\,m_\chi\Bigr)=\abs G\,m_{\chi_0}=0,
		\]
		while the term $a=1$ of the outer sum is $\sum_\chi m_\chi>0$. So there is $a\in G$ with $c_a\coloneqq\sum_\chi\overline{\chi(a)}m_\chi<0$; $c_a$ is real since $m_{\bar\chi}=m_\chi$. For this $a$, by \cref{eq:Ga} and the residues of $F_\chi$, as $w\downarrow\beta^*-1$ along the real axis,
		\[
		G_a(w)=\frac{q_0^w-1}{w}\cdot\frac{c_a}{\abs G}\cdot\frac1{w-(\beta^*-1)}+O(1)\longrightarrow-\infty,
		\]
		because $\frac{q_0^w-1}w>0$ for real $w\ne0$. On the other hand $G_a$ is, by Step~1, meromorphic on $\re w>-\frac12$ with no real poles in $(\beta^*-1,\infty)$: the only candidates are $0$ (regular by Step~2) and $\beta-1$ for real zeros $\beta>\beta^*$, of which there are none in $(1-\delta,1)$, and $\beta\ge1$ is impossible. Now apply Lemma~\ref{lem:landau}. If $\sigma_c(G_a)>\beta^*-1$, then $\sigma_c$ is a real singularity of $G_a$ in $(\beta^*-1,0]$, which does not exist. If $\sigma_c(G_a)<\beta^*-1$, then $G_a$ is holomorphic at $\beta^*-1$, contradicting the pole. If $\sigma_c(G_a)=\beta^*-1$, then $G_a\ge0$ on $(\sigma_c,\infty)$ by Lemma~\ref{lem:landau}, contradicting $G_a(w)\to-\infty$. Hence no $L(s,\chi)$ with $\chi\in\widehat G$ has a real zero in $(1-\delta,1)$.
		
		\emph{Step 4: all zeros.} By Step~3 and Step~2, each $G_a$ is holomorphic at every real point of $(-\delta,\infty)$. By Lemma~\ref{lem:landau}, $\sigma_c(G_a)\le-\delta$, so $G_a$ is holomorphic on $\re w>-\delta$, and therefore so is $\sum_{\chi}\overline{\chi(a)}F_\chi(w)$ for $-\delta<\re w<0$, by \cref{eq:Ga}. Inverting \cref{eq:orth},
		\[
		F_\chi(w)=\sum_{a\in G}\chi(a)\cdot\frac1{\abs G}\sum_{\chi'\in\widehat G}\overline{\chi'(a)}F_{\chi'}(w),
		\]
		so every $F_\chi$, $\chi\in\widehat G$, is holomorphic on $-\delta<\re w<0$. By \cref{eq:F}, $L(s,\chi)$ has no zeros with $1-\delta<\re s<1$, and none with $\re s\ge1$ by the classical theory.
	\end{proof}
	
	\begin{remark}\label{rem:needed}
		\begin{enumerate}[label=\textup{(\alph*)}]
			\item The hypothesis is one-sided: only upper bounds for the masses $\cM_a$. Lower bounds come for free from the upper bounds for the other classes, since $\sum_a\cM_a(X)=\log q_0+O(1)$, but this is not used; the Landau argument does not need it.
			\item The constants $C_a$ may depend on $q$, $q_0$ and $\delta$. For $X<q^{c}$ one may take $C_a=(\log q_0+2E_0)q^{c\delta}$, so \cref{eq:window} need only be verified for $X\ge q^c$, which is the range in which ATG bounds are uniform.
			\item Prime powers never enter: $\cM_a$ is a sum over primes, and the prime-power part of $-L'/L$ is absorbed into \cref{eq:F}.
			\item No zero other than a real one is ever discussed. Complex zeros are excluded by the holomorphy conclusion of Lemma~\ref{lem:landau}, not by estimating their contribution.
			\item The statement and proof go through verbatim for an abelian extension $F/k$ of number fields with Galois group $G$, with $\cC_a$ the primes $\pp$ of $k$ with $\Frob_\pp=a$, Hecke $L$-functions in place of Dirichlet $L$-functions, and $\zeta_k$ in place of $\zeta$, provided $\zeta_k$ has no real zeros in $(1-\delta,1)$. For $k=\QQ(\sqrt{-3})$, the base field of \cref{thm:oai}, this is the case for $\delta$ below the Landau--Siegel threshold, which is excluded by \cite{openai2026siegel}. For a nonabelian Galois extension the same argument, run over conjugacy classes and Artin $L$-functions, excludes zeros of the Artin $L$-functions in $\re s>1-\delta$, with $m_\chi$ the orders of the real zero in the Artin $L$-functions, which may be negative for nonabelian $\chi$; the argument of Step~3 only uses $\sum_a c_a=\abs G\,m_{\chi_0}$ and $c_1=\sum_\chi\chi(1)m_\chi$, and requires the latter to be positive, which holds if $\zeta_F=\prod L(s,\chi)^{\chi(1)}$ vanishes at $\beta^*$.
		\end{enumerate}
	\end{remark}
	
	\begin{remark}[Converse]
		If every $L(s,\chi)$, $\chi\in\widehat G$, is zero-free in $\re s>1-\delta$, then \cref{eq:window} holds with any $\delta'<\delta$, by the explicit formula; so \cref{thm:reduction} is sharp up to $\varepsilon$ in the exponent. The content of the theorem is the direction proved: that the one-sided, logarithmically weighted, window form of the prime number theorem with power saving is equivalent to the zero-free half-plane. This form is weaker-looking than the M\"obius form used in \cite[\S3]{OAIQRH}, which requires two-sided cancellation in $\sum\mu(n)\psi(n)W(Nn/D)$, and it is the form that comparison theorems produce.
	\end{remark}
	
	\subsection{A density version with Gaussian windows}\label{sec:density}
	
	The ATG machinery of \cref{sec:erh} does not produce \cref{eq:window} at every $X$. It produces, for window sets of our choosing, a bound at a positive proportion of the positions in every long logarithmic range. We show that this suffices once the sharp window is replaced by a Gaussian in logarithmic scale. For $\nu>0$, $X\ge3$ and $Y>0$ put $V\coloneqq\nu\log X$ and
	\begin{equation}\label{eq:gauss-window}
		\cM_a^{\nu}(Y;X)\coloneqq\sum_{p\in\cC_a}\frac{\log p}p\,W\Bigl(\log\frac pY\Bigr),\qquad W(u)\coloneqq\frac{\log q_0}{\sqrt{2\pi V}}\,e^{-u^2/2V},
	\end{equation}
	so that $\int W=\log q_0$ and the expected mass is again $\abs G^{-1}\log q_0$. The scale $X$ fixes the variance and $Y$ the centre; we take $Y$ in the range $[X,X^{1+c}]$.
	
	\begin{theorem}[Density version]\label{thm:density}
		Let $0<\eta<\frac12$. Suppose there are $\nu_0,c_0>0$ such that for every $\nu\in(0,\nu_0]$, every $c\in(0,c_0]$ and every $a\in G$ there are $\theta\in(0,\frac12)$, $C>0$ and $X_0$ with the following property: for all $X\ge X_0$, the set
		\[
		D_a(X)\coloneqq\Bigl\{u\in[0,c\log X]:\ \cM_a^\nu(Xe^u;X)\le\frac{\log q_0}{\abs G}+C\,(Xe^u)^{-\eta}\Bigr\}
		\]
		has Lebesgue measure at least $(1-\theta)\,c\log X$. Then $L(s,\chi)\ne0$ for $\re s>1-\eta$ and every $\chi\in\widehat G$.
	\end{theorem}
	
	\begin{proof}
		Throughout, $\tau\coloneqq\frac12-\eta>0$, and $X$ is large in terms of $q,q_0,\nu$.
		
		\emph{Step 1: the explicit formula.} The two-sided Laplace transform of $W$ is $\widehat W(w)=\int_\RR W(u)e^{wu}\,du=(\log q_0)e^{Vw^2/2}$, an entire function, and $W(u)=\frac1{2\pi i}\int_{(w_0)}\widehat W(w)e^{-wu}\,dw$ for every real $w_0$. For $Y>0$ and $w_0>0$ this and \cref{eq:F} give
		\[
		\sum_p\chi(p)\frac{\log p}p\,W\Bigl(\log\frac pY\Bigr)=\frac1{2\pi i}\int_{(w_0)}F_\chi(w)\,\widehat W(w)\,Y^{w}\,dw .
		\]
		We shift the contour to $\re w=\sigma_0$ with $\sigma_0\in I_\tau\coloneqq[-\frac12+\frac\tau8,-\frac12+\frac\tau4]$, chosen as follows. For $-1\le\re s\le2$ we have $\frac{L'}L(s,\chi)=\sum_{\abs{\gamma-\im s}\le1}\frac1{s-\varrho}+O(\log(q(\abs{\im s}+2)))$, the sum being over the nontrivial zeros $\varrho=\beta+i\gamma$ of $L(s,\chi)$ \cite[Chapter~16]{Davenport}, and the double sum in \cref{eq:F} is bounded on $\re w\ge-\frac12+\frac\tau8$. Since $\int_{-1}^1\bigl(a^2+v^2\bigr)^{-1/2}dv\le2+2\log^+(1/\abs a)$, we get for $\sigma\in I_\tau$
		\[
		A_\chi(\sigma)\coloneqq\int_\RR\abs{F_\chi(\sigma+it)}\,e^{-t^2/2}\,dt\;\ll\;1+\sum_{\varrho}e^{-(\abs\gamma-1)_+^2/2}\Bigl(1+\log^+\frac1{\abs{1+\sigma-\beta}}\Bigr),
		\]
		and $\int_{I_\tau}\log^+\frac1{\abs{1+\sigma-\beta}}\,d\sigma\le2$ for every $\beta$, while $\sum_\varrho e^{-(\abs\gamma-1)_+^2/2}<\infty$ by the zero-counting bound $N_\chi(t+1)-N_\chi(t)\ll\log(q(t+2))$, where $N_\chi(t)$ is the number of zeros with $\abs\gamma\le t$. Hence $\int_{I_\tau}A_\chi(\sigma)\,d\sigma<\infty$ for every $\chi\in\widehat G$, and we may fix $\sigma_0\in I_\tau$ with $A_\chi(\sigma_0)<\infty$ for all $\chi\in\widehat G$ and such that no $L(s,\chi)$, $\chi\in\widehat G$, has a zero on the line $\re s=1+\sigma_0$. The horizontal segments at height $\pm T$ contribute $o(1)$ as $T\to\infty$ along a sequence on which $L'/L(s,\chi)\ll\log^2(qT)$ for $-1\le\re s\le2$ \cite[Chapter~16]{Davenport}, because $\abs{\widehat W(w)}=(\log q_0)e^{V(\re w)^2/2}e^{-V(\im w)^2/2}$. On the line $\re w=\sigma_0$ we have $e^{-Vt^2/2}\le e^{-t^2/2}$ once $V\ge1$, so the remaining integral is at most $\frac{\log q_0}{2\pi}e^{V\sigma_0^2/2}Y^{\sigma_0}A_\chi(\sigma_0)$. The residues at the poles of $F_\chi$ give
		\begin{equation}\label{eq:gauss-explicit}
			\sum_p\chi(p)\frac{\log p}p\,W\Bigl(\log\frac pY\Bigr)=\delta_{\chi=\chi_0}\log q_0-\sum_{\beta>1+\sigma_0}m_\chi(\varrho)\,Y^{\varrho-1}\,\widehat W(\varrho-1)+O\bigl(X^{\nu/8}\,Y^{\sigma_0}\bigr),
		\end{equation}
		where $\varrho=\beta+i\gamma$ runs over the zeros of $L(s,\chi)$ with $\beta>1+\sigma_0$, $m_\chi(\varrho)$ is the multiplicity, and we used $\sigma_0^2\le\frac14$. Averaging over $\chi$ with \cref{eq:orth} and writing $Y^{\varrho-1}\widehat W(\varrho-1)=(\log q_0)\exp\bigl((\varrho-1)\log Y+\tfrac V2(\varrho-1)^2\bigr)$,
		\begin{equation}\label{eq:Fa}
			\cM_a^\nu(Y;X)-\frac{\log q_0}{\abs G}=-\frac{\log q_0}{\abs G}\sum_{\beta>1+\sigma_0}c_a(\varrho)\,e^{(\varrho-1)\log Y+\frac V2(\varrho-1)^2}+O\bigl(X^{\nu/8}\,Y^{\sigma_0}\bigr),
		\end{equation}
		with $c_a(\varrho)\coloneqq\sum_{\chi\in\widehat G}\overline{\chi(a)}\,m_\chi(\varrho)$ and $\varrho$ now over all zeros of $\prod_\chi L(s,\chi)$ with $\beta>1+\sigma_0$. For $Y=Xe^u$ with $u\ge0$, the modulus of the exponential is $X^{E(\varrho;u)}$ with
		\[
		E(\varrho;u)\coloneqq(\beta-1)\Bigl(1+\frac u{\log X}\Bigr)+\frac\nu2\bigl((\beta-1)^2-\gamma^2\bigr),
		\]
		and its argument is $\gamma\log Y+V(\beta-1)\gamma=\gamma u+\gamma\bigl(1+\nu(\beta-1)\bigr)\log X$, an affine function of $u$ with slope $\gamma$. Since $Y\ge X$ and $\sigma_0\le-\frac12+\frac\tau4$, the error term in \cref{eq:Fa} is $O(X^{\nu/8-1/2+\tau/4})$; if $\nu\le\tau$ this is $O(X^{-\eta-5\tau/8})$.
		
		\emph{Step 2: isolating one zero.} Suppose some $L(s,\chi)$, $\chi\in\widehat G$, has a zero $\varrho^*=\beta^*+i\gamma^*$ with $\beta^*>1-\eta$, and put $\varepsilon\coloneqq\beta^*-(1-\eta)>0$. Let $\nu_1\coloneqq\min\bigl(\nu_0,\tau,\varepsilon/(2+2\gamma^{*2})\bigr)$; note $\tau<\frac12$. For $\nu\le\nu_1$ we have $\tfrac\nu2\gamma^{*2}\le\varepsilon/4$ and hence $E(\varrho^*;0)\ge\beta^*-1-\varepsilon/4>-\eta+\varepsilon/2$; also $\beta^*>1-\eta>1+\sigma_0$, so $\varrho^*$ occurs in \cref{eq:Fa}. Call a zero \emph{relevant} for $\nu$ if $E(\varrho;0)\ge-\eta+\varepsilon/2$; since $\beta-1\le0$ and $(\beta-1)^2\le\frac14$, a relevant zero has $\nu\gamma^2/2\le\frac18+\eta\le1$, so $\abs\gamma\le\gamma_T\coloneqq\sqrt{4/\nu_1}$ for all $\nu\in[\nu_1/2,\nu_1]$. Let $Z_T$ be the finite set of zeros of $\prod_\chi L(s,\chi)$ with $\beta>1+\sigma_0$ and $\abs{\gamma}\le\gamma_T$; it contains $\varrho^*$. For each $\varrho\in Z_T$, $\nu\mapsto E(\varrho;0)$ is affine; two zeros that are neither equal nor complex conjugate have distinct affine functions (the constant terms $\beta-1$ or the slopes $\frac12((\beta-1)^2-\gamma^2)$ differ), so they agree for at most one $\nu$. Choose $\nu\in[\nu_1/2,\nu_1]$ avoiding these finitely many values. Then $E(\cdot;0)$ attains its maximum $E_1$ over $Z_T$ at a unique zero $\varrho_1=\beta_1+i\gamma_1$ up to conjugation, $E_1\ge E(\varrho^*;0)>-\eta+\varepsilon/2$, and
		\[
		g\coloneqq E_1-\max\Bigl(-\eta+\frac\varepsilon2,\ \max_{\varrho\in Z_T\setminus\{\varrho_1,\bar\varrho_1\}}E(\varrho;0)\Bigr)>0 .
		\]
		Choose $c\in(0,c_0]$ with $c\le\min\bigl(\frac14,\frac\varepsilon4\bigr)$ and $c\le g/\bigl(2\max_{\varrho\in Z_T}\abs{\beta-\beta_1}\bigr)$ (the last condition being void if that maximum is $0$). Since $E(\varrho;u)-E(\varrho_1;u)=E(\varrho;0)-E_1+(\beta-\beta_1)u/\log X$, we get for $0\le u\le c\log X$ and $\varrho\in Z_T\setminus\{\varrho_1,\bar\varrho_1\}$
		\begin{equation}\label{eq:gap}
			E(\varrho;u)\le E(\varrho_1;u)-\frac g2 ,\qquad\text{and}\qquad E(\varrho_1;u)=E_1-(1-\beta_1)\frac u{\log X}\ge E_1-\frac c2>-\eta+\frac\varepsilon4 .
		\end{equation}
		In particular $X^{E(\varrho_1;u)}\ge X^{-\eta+\varepsilon/4}\ge X^{\varepsilon/4}\,Y^{-\eta}$ for $Y=Xe^u$, $u\ge0$. For zeros in \cref{eq:Fa} outside $Z_T$ we use $Y^{\beta-1}\le1$, $e^{\frac V2(\beta-1)^2}\le X^{\nu/8}$ and the zero-counting bound: their total contribution to \cref{eq:Fa} is
		\[
		\ll\sum_{n\ge\gamma_T}\log(qn)\,X^{\nu/8-\nu n^2/2}\ll X^{\nu/8-\nu\gamma_T^2/2}\le X^{\nu/8-2\nu/\nu_1}\le X^{-15/16},
		\]
		using $\nu\ge\nu_1/2$ and $\nu\le\frac12$. Both this and the error term of \cref{eq:Fa}, which is $O(X^{-\eta-5\tau/8})$ because $\nu\le\tau$, are $o\bigl(X^{-\eta+\varepsilon/4}\bigr)$.
		
		\emph{Step 3: a class that sees the zero.} The coefficients satisfy $\sum_{a\in G}c_a(\varrho)=\abs G\,m_{\chi_0}(\varrho)$ and $c_1(\varrho)=\sum_\chi m_\chi(\varrho)>0$. If $\gamma_1\ne0$, fix any $a$ with $c_a(\varrho_1)\ne0$; such $a$ exists because $c_1(\varrho_1)>0$. If $\gamma_1=0$, then $\varrho_1=\beta_1\in(\frac12,1)$ is real, $m_{\chi_0}(\beta_1)=0$ because $\zeta$ has no real zeros in $(0,1)$ and $L(s,\chi_0)$ differs from $\zeta$ by Euler factors with zeros on $\re s=0$; hence $\sum_ac_a(\beta_1)=0$ while $c_1(\beta_1)>0$, and we fix $a$ with $c_a(\beta_1)<0$.
		
		\emph{Step 4: contradiction.} With $\nu$, $c$ and $a$ now fixed, let $\theta<\frac12$, $C$ and $X_0$ be as in the hypothesis for this triple. By Steps~1 and~2, for $0\le u\le c\log X$ and $Y=Xe^u$,
		\[
		\cM_a^\nu(Y;X)-\frac{\log q_0}{\abs G}=-\frac{\log q_0}{\abs G}\,\re\bigl(2\,c_a(\varrho_1)\,e^{i\phi(u)}\bigr)X^{E(\varrho_1;u)}+O\bigl(X^{E(\varrho_1;u)-g/2}\bigr)+o\bigl(X^{-\eta+\varepsilon/4}\bigr),
		\]
		where $\phi$ is affine in $u$ with slope $\gamma_1$, and in the real case $\gamma_1=0$ the first term is $-2c_a(\beta_1)\frac{\log q_0}{\abs G}X^{E(\beta_1;u)}>0$. In the real case the right side is therefore at least $c'X^{\varepsilon/4}Y^{-\eta}$ for large $X$, which exceeds $CY^{-\eta}$; so $D_a(X)=\varnothing$ for large $X$, contradicting the hypothesis. In the complex case write $2c_a(\varrho_1)e^{i\phi(u)}=2\abs{c_a(\varrho_1)}e^{i(\phi(u)+\psi)}$. Fix $\varepsilon_1\in(0,1)$ with $\frac1\pi\arccos\varepsilon_1>\theta$, which is possible since $\theta<\frac12$. The set of $u\in[0,c\log X]$ with $\cos(\phi(u)+\psi)\le-\varepsilon_1$ has, as $X\to\infty$, measure at least $\bigl(\frac1\pi\arccos\varepsilon_1-o(1)\bigr)c\log X$, because $\phi$ is affine with slope $\gamma_1\ne0$ and the condition holds on a fixed proportion of each period. On that set the main term is at least $2\varepsilon_1\abs{c_a(\varrho_1)}\frac{\log q_0}{\abs G}X^{E(\varrho_1;u)}\ge c''X^{\varepsilon/4}Y^{-\eta}$, which dominates both error terms and $CY^{-\eta}$ for large $X$ (the first error is smaller than the main term by the factor $X^{-g/2}$). This set is therefore disjoint from $D_a(X)$, and the two sets have total measure exceeding $\bigl(\frac1\pi\arccos\varepsilon_1+1-\theta-o(1)\bigr)c\log X>c\log X$, a contradiction.
	\end{proof}
	
	\begin{remark}[Sharp windows]
		We do not know whether \cref{thm:density} holds for the sharp window $\cM_a$ of \cref{eq:window} in place of $\cM_a^\nu$. The difficulty is genuine: the contribution of the zeros to $\cM_a(Y)-\abs G^{-1}\log q_0$ is a trigonometric sum in $\log Y$ with coefficients of size $Y^{\beta-1}$, and a mean-zero trigonometric sum can be nonpositive except on a set of arbitrarily small measure (the Fej\'er kernel minus one). The Gaussian factor $e^{-V\gamma^2/2}$ removes this by making one zero dominate all others by a power of $X$; without it one would have to control the interference of all zeros at once. The role of the free parameter $\nu$ is exactly this: a choice of $\nu$ selects the dominant zero, and different $\nu$ may select different zeros. This is also why the hypothesis is required for all small $\nu$.
	\end{remark}
	
	\begin{remark}[Relation to {\cite[Part~I]{OAI2026ERH}}]
		\Cref{thm:density} is a stripped-down version of \cite[Lemma~3.3 and Theorem~3.1]{OAI2026ERH}, which perform the same Gaussian isolation for Artin $L$-functions of an arbitrary Galois extension and also prove the converse. The present version is two pages because it is for Dirichlet characters, proves only the direction needed, and takes the window sets as given; Lemma~\ref{lem:bridge} below supplies the conversion from interval sets to Gaussian weights that their construction requires.
	\end{remark}
	\section{The amplified window ledger}\label{sec:ledger}
	
	We now describe the ATG input, in the setting of \cref{sec:frobenius}: $F$ is the fixed field of $\cH$, $\Gal(F/\QQ)=G$, and a placed tensor $T$ over $\OO_F$ on a finite $S\subset\RR^2$ has local losses $\delta_{\lambda,v}(T)\ge0$ at $v\in M_F^0$ satisfying the comparison inequality \cref{eq:adelic}, which holds at the flattening level by \cref{thm:cut-adelic} and for general placed tensors by \cref{thm:planar-adelic}. We use it in the form of Proposition~\ref{prop:ledger}: the tensor is asked to read the primes of a class in a window with multiplicity $m$, relative to a normalisation $\Nrm(T)$, and the ledger \cref{eq:ledger-general} then bounds their mass.

	\subsection{The hypothesis}
	Fix an auxiliary prime $q_0$ that splits completely in $F$, so that $b^{q_0}\equiv b\pmod{q_0}$ for all $b\in\OO_F$, hence $b^{m}\equiv b\pmod{q_0}$ for $m=q_0^k$. The amplification mechanism of \cite{OAI2026ERH}, as described there and in \cite{Eto2026ERH}, uses this Frobenius at $q_0$ to impose multiplicity $m$ at every prime of a window simultaneously, at an archimedean cost governed by base-$q_0$ digit arithmetic rather than by the size of the window. We isolate what we take to be its finite-scale output. At multiplicity $m=1$, and with the window $(X,q_0X]$ replaced by $[2,X]$, the analogue of the tensor asked for below is the determinant of \cite[Theorem~1]{Kominers2026}, whose cost is $\abs G^{-1}(\log X+\frac12\log\abs{\operatorname{disc}F})$ rather than $\abs G^{-1}\log q_0$.
	
	\begin{hypothesis}[Amplified window ledger with exponent $\eta$]\label{hyp:amp}
		Let $\eta\in(0,\frac12)$. There are constants $c_2,\Cerr>0$ and $X_0(q_0)\ge q_0$, depending on $\eta$ and $q_0$ only, such that for every $a\in G$, every $X\ge\max(q^{c_2},X_0(q_0))$, and every $m=q_0^k\le X^\eta$, there exist a finite placement $S$, a scale $\lambda>0$, and a nonzero integral placed tensor $T$ over $\OO_F$ with output normalisation $\Nrm(T)>0$, such that, with $A\coloneqq\floor{\sqrt{\log m}}$:
		\begin{enumerate}[label=(H\arabic*)]
			\item\label{H1} \emph{Class divisibility.} For every $p\in\cC_a\cap(X,q_0X]$,
			\[
			\frac1{\lambda\Nrm(T)}\sum_{v\mid p}w_v\,\delta_{\lambda,v}(T)\ge m\,\frac{p-1}{p^2}\log p-\frac{\Cerr}X.
			\]
			\item\label{H2} \emph{Archimedean budget.}
			\[
			\frac{h_\infty(T)}{\Nrm(T)}\le\frac{m}{\abs G}\log q_0+A\log q_0+\Cerr.
			\]
		\end{enumerate}
	\end{hypothesis}
	
	The weight $\frac{p-1}{p^2}\log p=\frac{\log p}p-\frac{\log p}{p^2}$ in \ref{H1} is the one produced by Dwork-type congruences \cite{Dwork1962}; the term $A\log q_0$ in \ref{H2} is the separation cost of the digit construction. In \cite{OAI2026ERH} a third condition appears, a lower bound $e(T)\ge c_{\mathrm{geom}}A$ for the loss at $q_0$ itself; it improves the constants below but is not needed, since that loss is nonnegative in any case.
	
	\subsection{The ledger}
	
	\begin{theorem}\label{thm:ledger}
		Assume Hypothesis~\ref{hyp:amp} with exponent $\eta$. Then for every $a\in G$ and every $X\ge\max(q^{c_2},X_0(q_0))$,
		\begin{equation}\label{eq:ledger}
			\cM_a(X)\le\frac{\log q_0}{\abs G}+\frac{2q_0\bigl(\log q_0\sqrt{\log X}+\Cerr(1+q_0)\bigr)}{X^\eta}+O\Bigl(\frac{\log X}{X}\Bigr).
		\end{equation}
		Consequently \cref{eq:window} holds with $\delta=\eta-\varepsilon$ for every $\varepsilon>0$, with $C_a$ depending on $q,q_0,\eta,\varepsilon$, and \cref{thm:intro-main} follows from \cref{thm:reduction}.
	\end{theorem}
	
	\begin{proof}
		Choose $m=q_0^k$ maximal with $m\le X^\eta$, so $m\ge q_0^{-1}X^\eta$ and $A\le\sqrt{\log X}$. Apply \cref{eq:adelic} to the tensor $T$ of Hypothesis~\ref{hyp:amp}, keeping on the left only the places above the primes of $\cC_a\cap(X,q_0X]$; divide by $\lambda\Nrm(T)$ and insert \ref{H1} and \ref{H2}:
		\[
		\sum_{\substack{p\in\cC_a\\X<p\le q_0X}}\Bigl(m\,\frac{p-1}{p^2}\log p-\frac{\Cerr}X\Bigr)\le\frac{m}{\abs G}\log q_0+A\log q_0+\Cerr.
		\]
		There are at most $q_0X$ primes in the window, so the terms $\Cerr/X$ sum to at most $q_0\Cerr$; and $\sum_{X<p\le q_0X}\frac{\log p}{p^2}\le\frac{\log(q_0X)}{X}\sum_{X<p\le q_0X}\frac1p\ll\frac{\log X}X$. Dividing by $m$,
		\[
		\cM_a(X)\le\frac{\log q_0}{\abs G}+\frac{A\log q_0+\Cerr(1+q_0)}m+O\Bigl(\frac{\log X}X\Bigr),
		\]
		and $m\ge X^\eta/q_0$, $A\le\sqrt{\log X}$ give \cref{eq:ledger}. Since $\sqrt{\log X}\ll_\varepsilon X^{\varepsilon}$ and $\frac{\log X}X\ll X^{-\eta}$, the right side of \cref{eq:ledger} is at most $\abs G^{-1}\log q_0+C'X^{-(\eta-\varepsilon)}$ for $X\ge\max(q^{c_2},X_0)$, and for smaller $X$ the trivial bound $\cM_a\le\log q_0+2E_0$ gives \cref{eq:window} after enlarging the constant.
	\end{proof}
	
	\begin{remark}[Where the difficulty lies]\label{rem:difficulty}
		The condition that $T$ be nonzero is not the innocuous one it appears to be. The losses in \ref{H1} are measured relative to the geometric functional of $T$, and \ref{H1} and \ref{H2} are normalised by the same $\Nrm(T)$. They can hold together only if the outputs carry a definite share of the functional after the auxiliary data needed for the multiplicity have been accounted for. This is the arithmetic analogue of $f\not\equiv0$ in Stepanov's method, and in \cite{OAI2026ERH} it is a theorem in its own right (their Theorem~5.6); see \cref{sec:erh}. An earlier formulation by the author included a condition $e(T)\ge c_{\mathrm{geom}}A$ as a proxy for it; dropping it from the statement of Hypothesis~\ref{hyp:amp} moves the difficulty into \ref{H1}, it does not remove it.
	\end{remark}
	
	\subsection{The ledger in density form}\label{sec:ledger-density}
	
	As per the author's reading, the construction of \cite{OAI2026ERH} does not produce the tensor of Hypothesis~\ref{hyp:amp} for one window at one scale. It produces, at each scale $X$, one tensor whose local losses are read simultaneously at many dilations $s$ of a band, for a window set $E$ that may be any union of intervals with the regularity properties below, and it controls the losses at a positive proportion of those dilations (\cref{sec:erh}). We formalise the shape of this output as a hypothesis. For a measurable $E\subset(0,\infty)$ write $\abs E_\times\coloneqq\int_E dt/t$ for its logarithmic measure.
	
	\begin{definition}[Regular window sets and combs]\label{def:regular}
		Let $m\ge2$ and $\xi>0$. A \emph{regular window set} is a set $E\subset[m^{-\xi},m^{\xi}]$ that is a union of at most $m^3$ intervals, each of logarithmic length at least $m^{-3}$, with logarithmic gaps at least $m^{-3}$ between distinct components, and with $\frac12\log q_0\le\abs E_\times\le2\log q_0$. A \emph{comb} is a finite set $\cD\subset[m^{-\xi},m^{\xi}]$ of dilations whose consecutive logarithmic gaps lie in $[1,2]$. For $Y>0$ write
		\[
		S_a(Y;E)\coloneqq\sum_{\substack{p\in\cC_a\\ p/Y\in E}}\frac{\log p}p .
		\]
	\end{definition}
	
	The expected value of $S_a(Y;E)$ is $\abs E_\times/\abs G$, by the prime number theorem in arithmetic progressions; the hypothesis asks for the corresponding upper bound at most dilations of every comb, with the power saving $1/m$ up to a logarithm.
	
	\begin{hypothesis}[Ledger in density form, exponent $\eta$]\label{hyp:density}
		Let $\eta\in(0,\frac12)$. There is $\xi>0$ such that for every $\xi_1\in(0,\xi]$ there are $\theta\in(0,\frac12)$, $C>0$ and $X_0$ with the following property. For every $a\in G$ and every $X\ge X_0$, with $m=q_0^k$ the largest power of $q_0$ not exceeding $X^\eta$, every regular window set $E$ and every comb $\cD$ with at least $\xi_1\log m$ elements \textup(for these $m$ and $\xi$\textup), at least $(1-\theta)\abs\cD$ dilations $s\in\cD$ satisfy
		\begin{equation}\label{eq:density-ledger}
			S_a(X/s;E)\le\frac{\abs E_\times}{\abs G}+C\,\frac{\log m}{m}.
		\end{equation}
	\end{hypothesis}
	
	Hypothesis~\ref{hyp:density} is weaker than Hypothesis~\ref{hyp:amp} in two respects, a proportion of dilations instead of all and a comb of scale $X$ instead of every $X$, and stronger in two: arbitrary regular $E$ instead of the sharp window, and combs of every proportional length $\xi_1\log m$ rather than a single band. The last requirement is what makes a density statement at every logarithmic scale $c\log X$ possible, which is what \cref{thm:density} needs; for a single comb length it would only give \cref{thm:density} for a single $c$. Shrinking $\xi$ weakens the hypothesis, since regular window sets and combs for a smaller $\xi$ are regular window sets and combs for the larger one; we may therefore assume
	\begin{equation}\label{eq:xi-small}
		\xi\le\min\Bigl(1,\ \frac1{2\eta}-1\Bigr),\qquad\text{so that}\qquad 1-(2+\xi)\eta\ge\tfrac12-\eta=\tau>0 .
	\end{equation}
	The following lemma converts the freedom in $E$ into Gaussian smoothing. We use two elementary facts. First, by partial summation and \cref{eq:mertens}, for every nonnegative $f$ of bounded variation on $\RR$ tending to $0$ at $\pm\infty$ and every $Y>0$,
	\begin{equation}\label{eq:mertens-smooth}
		\sum_p\frac{\log p}p\,f\Bigl(\log\frac pY\Bigr)\le\int_\RR f+2E_0\operatorname{Var}(f).
	\end{equation}
	Second, Hoeffding's inequality: if $Z_1,\dots,Z_n$ are independent with $Z_i\in[0,b_i]$, then $\PP\bigl(\abs{\sum_iZ_i-\EE\sum_iZ_i}\ge t\bigr)\le2\exp\bigl(-2t^2/\sum_ib_i^2\bigr)$.
	
	\begin{lemma}[From interval sets to Gaussian windows]\label{lem:bridge}
		Assume Hypothesis~\ref{hyp:density} with $\xi$ as in \cref{eq:xi-small}, let $0<\eta'<\eta$, and put $\nu_0\coloneqq\xi^2\eta^2/32$ and $c_0\coloneqq\min\bigl(\xi\eta/2,(\eta-\eta')/2\eta\bigr)$. Then for every $\nu\in(0,\nu_0]$, $c\in(0,c_0]$ and $a\in G$ there are $\theta'\in(0,\frac12)$, $C'$ and $X_1$ such that for all $X\ge X_1$ the set
		\[
		\Bigl\{u\in[0,c\log X]:\ \cM_a^\nu(Xe^u;X)\le\frac{\log q_0}{\abs G}+C'\,(Xe^u)^{-\eta'}\Bigr\}
		\]
		has Lebesgue measure at least $(1-\theta')\,c\log X$. In particular the hypothesis of \cref{thm:density} holds for $\eta'$, with these $\nu_0$ and $c_0$.
	\end{lemma}
	
	\begin{proof}
		Fix $\nu$, $c$ and $a$, let $X$ be large, and put $V=\nu\log X$, $m$ the largest power of $q_0$ not exceeding $X^\eta$, $T_0\coloneqq\frac12\xi\log m$, $k\coloneqq\ceil{m^{5/2}}$ and $\ell\coloneqq(\log q_0)/k$. Let $\Lambda\coloneqq\ell\ZZ\cap[-T_0,T_0-\ell]$, so that the cells $[t,t+\ell)$, $t\in\Lambda$, partition $[-T_0,T_0)$.
		
		\emph{The random window set.} For $t\in\Lambda$ let $\xi_t$ be independent Bernoulli variables with $\PP(\xi_t=1)=W(t)$; this is a probability since $W\le(\log q_0)/\sqrt{2\pi V}\le1$ for large $X$. Put $E_\omega\coloneqq\bigcup_{t:\xi_t=1}\exp\bigl([t,t+\ell)\bigr)$. Then $E_\omega\subset[m^{-\xi},m^\xi]$, it is a union of at most $\abs\Lambda\le2T_0/\ell+1\le m^3$ intervals of logarithmic length $\ell\ge m^{-3}$ with gaps in $\ell\ZZ_{\ge1}$, and $\abs{E_\omega}_\times=\ell\sum_t\xi_t$. By Hoeffding with $b_t=\ell$ and $t=X^{-\eta}\log q_0$,
		\[
		\PP\Bigl(\bigl|\abs{E_\omega}_\times-\ell\sum_{t\in\Lambda}W(t)\bigr|\ge X^{-\eta}\log q_0\Bigr)\le2\exp\Bigl(-\frac{2X^{-2\eta}(\log q_0)^2}{\ell^2\abs\Lambda}\Bigr)\le2\exp\bigl(-X^{\eta/4}\bigr),
		\]
		since $\ell^2\abs\Lambda\le2T_0\ell\ll(\log X)\,m^{-5/2}\ll X^{-5\eta/2}\log X$. Moreover $\ell\sum_{t\in\Lambda}W(t)=\int_{-T_0}^{T_0}W+O\bigl(\ell\int\abs{W'}\bigr)=\log q_0+O(X^{-2\eta})$, because $\int\abs{W'}=2\sup W\le\log q_0$, $\ell\ll m^{-5/2}\ll X^{-2\eta}$, and $\int_{\abs t>T_0}W\le(\log q_0)e^{-T_0^2/2V}\le(\log q_0)X^{-2}$ by $T_0^2/2V\ge\xi^2\eta^2\log X/(16\nu)\ge2\log X$ for large $X$ (using $\log m\ge\eta\log X-\log q_0$ and $\nu\le\nu_0$). So outside an event of probability $\le2e^{-X^{\eta/4}}$,
		\begin{equation}\label{eq:measure-good}
			\abs{\abs{E_\omega}_\times-\log q_0}\le2X^{-\eta}\log q_0,
		\end{equation}
		and in particular $E_\omega$ is a regular window set.
		
		\emph{Mean.} For $Y\in[X,X^{2}]$ and $t\in\Lambda$ let $\mu_t(Y)$ be the mass $\sum\log p/p$ of the primes $p\in\cC_a$ with $\log(p/Y)\in[t,t+\ell)$, so that $S_a(Y;E_\omega)=\sum_{t\in\Lambda}\xi_t\mu_t(Y)$ and $\EE S_a(Y;E_\omega)=\sum_t W(t)\mu_t(Y)$. For a prime counted in $\mu_t(Y)$ we have $W(t)=W(\log(p/Y))\bigl(1+O(\ell T_0/V)\bigr)=W(\log(p/Y))\bigl(1+O(\ell/\nu)\bigr)$, since $\abs{(\log W)'(t)}=\abs t/V\le T_0/V$ on $[-T_0,T_0]$. The primes with $\abs{\log(p/Y)}\ge T_0$ are counted in $\cM_a^\nu(Y;X)$ but in no $\mu_t(Y)$, and for them $W(\log(p/Y))\le e^{-T_0^2/4V}g(\log(p/Y))$ with $g(t)\coloneqq(\log q_0)(2\pi V)^{-1/2}e^{-t^2/4V}$. Hence, by \cref{eq:mertens-smooth} applied to $W$ (with $\int W=\log q_0$ and $\operatorname{Var}W=2\sup W$) and to $g$,
		\[
		\EE S_a(Y;E_\omega)=\cM_a^\nu(Y;X)+O\Bigl(\frac\ell\nu\log q_0\Bigr)+O\bigl(e^{-T_0^2/4V}\log q_0\bigr)=\cM_a^\nu(Y;X)+O\bigl(X^{-2\eta}\bigr),
		\]
		since $e^{-T_0^2/4V}\le X^{-1}$.
		
		\emph{Concentration.} The primes counted in some $\mu_t(Y)$ lie in $[Ye^{-T_0},Ye^{T_0}]\subset[X^{1-\xi\eta/2},X^{3}]$, and $1-\xi\eta/2\ge1-\tau/2\ge2\eta+\tau$ by \cref{eq:xi-small}, since $\xi\eta\le\tau$. A cell of logarithmic length $\ell$ at $Y'\ge X^{1-\xi\eta/2}$ contains at most $2\ell Y'+1$ primes, each of weight at most $2\log Y'/Y'$, so $\mu_t(Y)\le4\ell\log Y'+2\log Y'/Y'\ll(\ell+X^{-1+\xi\eta/2})\log X$, while $\sum_t\mu_t(Y)\le2T_0+2E_0\ll\log X$ by \cref{eq:mertens}. Hence $\sum_t\mu_t(Y)^2\ll(\log X)^2\bigl(X^{-5\eta/2}+X^{-2\eta-\tau}\bigr)$, and Hoeffding with $Z_t=\xi_t\mu_t(Y)\in[0,\mu_t(Y)]$ gives, for large $X$,
		\[
		\PP\bigl(\abs{S_a(Y;E_\omega)-\EE S_a(Y;E_\omega)}\ge X^{-\eta}\bigr)\le2\exp\Bigl(-\frac{X^{c_1}}{(\log X)^3}\Bigr),\qquad c_1\coloneqq\min\bigl(\tfrac\eta2,\tau\bigr)>0.
		\]
		
		\emph{Combs.} For $\varsigma\in[0,1)$ let $\cD_\varsigma\coloneqq\{e^{\varsigma+n}:n\in\ZZ\}\cap[X^{-c},1]$, a comb for $\xi$ because $X^{c}\le m^{\xi}$ for large $X$ (as $c\le\xi\eta/2$ and $m\ge X^\eta/q_0$), with at least $c\log X-1\ge\xi_1\log m$ elements, where $\xi_1\coloneqq c/(2\eta)\le\xi/4$. Let $\theta=\theta(\xi_1)$, $C$ and $X_0$ be the constants of Hypothesis~\ref{hyp:density} for this $\xi_1$. Fix $\varsigma$. The comb has at most $c\log X+1$ elements, so by a union bound, for large $X$ there is $\omega=\omega(\varsigma)$ for which \cref{eq:measure-good} holds and $\abs{S_a(X/s;E_\omega)-\EE S_a(X/s;E_\omega)}\le X^{-\eta}$ for every $s\in\cD_\varsigma$; note $X/s\in[X,X^{1+c}]\subset[X,X^2]$. Apply Hypothesis~\ref{hyp:density} to $E_\omega$ and $\cD_\varsigma$: at least $(1-\theta)\abs{\cD_\varsigma}$ of the $s\in\cD_\varsigma$ satisfy \cref{eq:density-ledger}, and for these, by the mean and concentration estimates and \cref{eq:measure-good},
		\[
		\cM_a^\nu(X/s;X)\le S_a(X/s;E_\omega)+2X^{-\eta}\le\frac{\log q_0}{\abs G}+C\frac{\log m}m+2(1+\log q_0)X^{-\eta}\le\frac{\log q_0}{\abs G}+C''X^{-\eta}\log X ,
		\]
		using $m\ge X^\eta/q_0$. For $Y=X/s\in[X,X^{1+c}]$ we have $Y^{-\eta'}\ge X^{-\eta'(1+c)}\ge X^{-(\eta+\eta')/2}$ by the choice of $c_0$, and $X^{-\eta}\log X\ll X^{-(\eta+\eta')/2}$, so the right side is at most $\abs G^{-1}\log q_0+C'Y^{-\eta'}$ for large $X$, with $C'$ independent of $\varsigma$.
		
		\emph{Integration over $\varsigma$.} Let $\mathcal G\subset[0,c\log X]$ be the set of $u$ with $\cM_a^\nu(Xe^u;X)\le\abs G^{-1}\log q_0+C'(Xe^u)^{-\eta'}$; it is closed, since $u\mapsto\cM_a^\nu(Xe^u;X)$ is continuous. Writing $s=e^{-u}$, the preceding paragraph says that for every $\varsigma\in[0,1)$ at least $(1-\theta)\abs{\cD_\varsigma}\ge(1-\theta)(c\log X-1)$ of the points $u\in(-\varsigma+\ZZ)\cap[0,c\log X]$ lie in $\mathcal G$. By Fubini,
		\[
		\abs{\mathcal G}=\int_0^1\#\bigl(\mathcal G\cap(-\varsigma+\ZZ)\bigr)\,d\varsigma\ge(1-\theta)(c\log X-1)\ge(1-\theta')\,c\log X
		\]
		for any $\theta'\in(\theta,\frac12)$ and $X$ large.
	\end{proof}
	
	\begin{theorem}\label{thm:ledger-density}
		Hypothesis~\ref{hyp:density} with exponent $\eta$ implies $L(s,\chi)\ne0$ for $\re s>1-\eta$ and all $\chi\in\widehat G$.
	\end{theorem}
	
	\begin{proof}
		By Lemma~\ref{lem:bridge} the hypothesis of \cref{thm:density} holds for every $\eta'<\eta$, with $\nu_0=\xi^2\eta^2/32$ and $c_0=c_0(\eta')$; \cref{thm:density} gives $\re s>1-\eta'$ for every $\eta'<\eta$, hence $\re s>1-\eta$.
	\end{proof}
	
	\begin{remark}[Reading the ledger]
		The inequality \cref{eq:ledger} has a transparent structure. The expected mass of $\cC_a$ in the window is $\abs G^{-1}\log q_0$, and the archimedean budget \ref{H2} reproduces exactly this at leading order in $m$. Everything else---the separation term $A\log q_0$, the error $\Cerr$, the Dwork correction $\log p/p^2$---is of lower order in $m$, so dividing by the multiplicity leaves a power saving $X^{-\eta}$ up to logarithms. The whole difficulty of the quasi-Riemann hypothesis is thereby concentrated in a single question about placed tensors: can multiplicity $m=X^\eta$ be imposed at the primes of a window at cost $m/\abs G$ per unit of $\log q_0$, plus lower order? Any $\eta>0$ answers it.
	\end{remark}
	\section{Comparison with the OpenAI proof}\label{sec:comparison}
	
	We align the two architectures step by step, following the outline in \cite[\S2]{OAIQRH}.
	
	\begin{center}
		\small
		\begin{tabular}{@{}p{0.47\textwidth}p{0.47\textwidth}@{}}
			\toprule
			\textbf{OpenAI \cite{OAIQRH}} & \textbf{ATG route (this paper)}\\
			\midrule
			\emph{Target.} Power saving $A_1(D)\ll D^{1-\delta+\varepsilon}$ in the twisted M\"obius sum, two-sided, for each $\psi$. & \emph{Target.} One-sided bound $\cM_a(X)\le\abs G^{-1}\log q_0+C_aX^{-\delta}$ on the window mass of each Frobenius class.\\[3pt]
			\emph{Reduction to zeros.} Mellin transform $L^S(s,\psi)\int A_1(D)D^{-s}dD/D=\widehat W(s)$; a zero $\varrho$ gives $0=\widehat W(\varrho)>0$ \cite[\S3]{OAIQRH}. & \emph{Reduction to zeros.} Pointwise: Landau's theorem on $\int g_aX^{-w-1}dX$ with $g_a\ge0$ (\cref{thm:reduction}). Density: explicit formula with Gaussian smoothing isolating one zero (\cref{thm:density}).\\[3pt]
			\emph{Family and extraction.} Sextic twists $A_u(D)$; $A_{p^6}\approx A_1$ for $Np\asymp H^{1/6}$; mean square over $Nu\le H=D^{1+\vartheta}$. Loss: the exponent $\frac1{12}$. & \emph{None.} The window bound is used directly; no family, no extraction, no loss of exponent at this step.\\[3pt]
			\emph{Mean square.} Poisson summation in $u$; $\mu(n)\gamma_{-1}(n)$ becomes a cubic Gauss sum $\gamma_2(n)$; cubic theta function of Kubota; cube inversion; recursive large sieve \cite[\S\S4--7]{OAIQRH}. & \emph{Ledger.} Comparison inequality \cref{eq:adelic} for one placed tensor per class and scale, read at a comb of dilations, with amplified multiplicity $m=X^\eta$ (Hypothesis~\ref{hyp:density}, \cref{thm:ledger-density}).\\[3pt]
			\emph{Exponent.} $\delta=\frac1{12}$ (short version), $\frac18$ (long version). & \emph{Exponent.} $\delta=\eta-\varepsilon$ for any amplification exponent $\eta$ that can be constructed; $\eta=\frac12-\delta'$ is aimed at in \cite{OAI2026ERH}.\\[3pt]
			\emph{Base field.} $\QQ(\sqrt{-3})$, needed for cubic reciprocity; Dirichlet $L$-functions by quadratic base change. & \emph{Base field.} Any; the class field $F$ of the characters in question. \\
			\bottomrule
		\end{tabular}
	\end{center}
	
	\medskip
	Three remarks on the comparison.
	
	First, the two reductions are not the same statement under different names. The M\"obius form is two-sided and unweighted; the window form is one-sided and logarithmically weighted. The former is what a mean square naturally proves, the latter is what a comparison inequality naturally proves. \Cref{thm:reduction} shows that the weaker-looking form carries the same conclusion, because Landau's theorem converts positivity into holomorphy.
	
	Second, the step that fixes the exponent in \cite{OAIQRH}, the extraction $A_{p^6}\approx A_1$, has no counterpart in the ATG route, where the exponent is the amplification exponent itself. In this sense the ATG route is not only shorter but structurally sharper: nothing is lost between the geometric input and the half-plane.
	
	Third, the ATG route is conditional on Hypothesis~\ref{hyp:density}, and the comparison is fair only to the extent that the hypothesis is established. The construction in \cite{OAI2026ERH} is the model for it; whether it establishes it is open (\cref{sec:erh}). The point of the present formulation is that a version with any $\eta>0$, and with constants uniform only in the weak sense of Remark~\ref{rem:needed}(b), would already give the quasi-Riemann hypothesis. The reader who wishes to compare lengths should therefore compare \cite[\S\S4--7]{OAIQRH} not with \cref{sec:reduction,sec:ledger} of this paper, which are short, but with Parts~III--VI of \cite{OAI2026ERH}, which are longer; see \cref{sec:erh}.
	
	\section{The hypotheses in the light of the ERH paper}\label{sec:erh}
	
	We now compare Hypothesis~\ref{hyp:amp,hyp:density} with the construction of the ERH paper \cite{OAI2026ERH}, on which they were modelled, and say precisely what is and is not established. Everything in this section that concerns the content of \cite{OAI2026ERH} is our reading of that paper.
	
	\subsection*{The architecture of \cite{OAI2026ERH}}
	The paper has $145$ pages in six parts. Part~I (pp.~19--25) proves a criterion, Theorem~3.1: $\zeta_K$ has a zero off the critical line if and only if, along a sequence $X\to\infty$ with $m\asymp X^{1/2-\delta}$, there are a set $E$ of logarithmic measure $\le b$ and an interval $I$ of dilations such that the weighted prime count $S_C(X,s;E)=\sum_{sp/X\in E}d_p\log p\,F_C(\Frob_p)$ exceeds $b/d+m^{-1+\xi}$ for every $s\in I$; and its Lemma~3.3 produces from a zero such an excess on a whole band $\mathcal B$ (denoted $\mathcal H$ there) of $\asymp\log m$ intervals of dilations inside $[m^{-\xi},m^\xi]$ (their Definition~3.2, ``regular data''). Part~II (pp.~37--61) develops the tensor functionals. The core is the pair of theorems on p.~36:
	\begin{itemize}
		\item \emph{Theorem~5.5 (arithmetic bound).} If the prime excess holds on $\mathcal B$, then every \emph{admissible} family of tensors has excess per output $e(T)\le o(1)$. Proved in Part~III (pp.~62--85).
		\item \emph{Theorem~5.6 (geometric construction).} For large fixed $q$ there is an admissible family with $e(T)\ge c_0A-o(A)$, $A=\floor{\sqrt{\log m}}$, $c_0>0$. Proved in Parts~IV--VI (pp.~86--142), which build the family digit by digit.
	\end{itemize}
	Here $e(T)=(J(T^+)-H(T)-\mathcal B_{\mathrm{low}})/n$ (their (5.1)): $J$ is a tensor functional over $\mathbb F_q$, $T^+$ is $T$ with the exact values of the $n$ outputs appended, and $\mathcal B_{\mathrm{low}}$ is the allowance for the auxiliary residues. Admissibility (their Definition~5.3) consists of a height bound $\log\abs{\sigma(y)}\le m\log q/d+o(\log m)$ on the outputs, an archimedean budget (5.3) of size $nm^{2+50\xi}$ for the auxiliary signals, and a \emph{tag test}: for every prime $p\ge X/m^{5\xi}$ and every ``virtual spectral algebra'' at $p$ satisfying two initial conditions, each output passes $m$ tags at every momentum of horizontal coordinate one. The construction uses only the lengths, gaps and covering properties of $E$ and $\mathcal B$ (their remark after Lemma~3.3), which is why Hypothesis~\ref{hyp:density} quantifies over all regular window sets; the requirement in Hypothesis~\ref{hyp:density} that every comb of proportional length be controlled is ours, and is what Lemma~\ref{lem:bridge} needs.
	
	\subsection*{Where the primes enter, and the quantitative form of Theorem~5.5}
	Reading Part~III, the prime excess is used in exactly one place: the first stage of their \S12 (``high sensors''). There the surplus of the gain over the height is $r=m\bigl(S-\log q/d\bigr)$ per power, and their Corollary~11.3 bounds the pressure increment of a batch of sensors by $U+e^{-r/2}\sum\overline{D_f}$. They take $r\ge m^\xi/2$, but the argument only needs $e^{-r/2}m^{2\xi}\log m\to0$, that is $r\ge C\log m$. Stages~2 and~3 of \S12 obtain their surplus from the stage-1 reads through Frobenius (depths $\tfrac12\to\tfrac15\to\tfrac1{16}$), with no further use of the primes; stage~1 has $\asymp\log m$ batches, one at the centre of each component of $X^{-1}\mathcal B$, and stage~2 needs only a total core length $\gg\log m$ from them. If this reading is correct, Theorem~5.5 holds in the following quantitative form: \emph{if a fixed proportion of the stage-1 dilations $s\in\mathcal B$ satisfy $S_C(X,s;E)\ge\log q/d+C\log m/m$, then $e(T)\le o(1)$.} Combined with Theorem~5.6, whose $e(T)\ge c_0A\to\infty$, this would give: for every large $X$, a fixed proportion of the batch dilations have $S_C(X,s;E)<\log q/d+C\log m/m$. For $E$ a regular window set, $\mathcal B$ a comb in our sense, and $F$ the abelian field cut out by $\cH\le(\ZZ/q)^\times$ with $d=\abs G$ and the Frobenius class $C=\{\sigma_a\}$, this would be Hypothesis~\ref{hyp:density} with $\eta=\frac12-\delta$, provided our reading of the quantitative dependence in their \S12 is correct and their regularity conditions on $E$ and $\mathcal B$ match ours; we have verified neither in detail. 
	
	We have not checked every step of Parts~II--VI of \cite{OAI2026ERH}; the statement above records our reading of where the excess is used and with what dependence on its size. We do not claim Hypothesis~\ref{hyp:density} as a theorem.
	
	\subsection*{What Hypothesis~\ref{hyp:amp} adds}
	Hypothesis~\ref{hyp:amp} asks for the ledger at one sharp window and one scale. The construction of \cite{OAI2026ERH} reads one tensor at $\asymp\log m$ dilations and controls only a proportion of them, because the later stages of \S12 need the stage-1 reads at many dilations to propagate. So Hypothesis~\ref{hyp:amp} is not of the shape of what the ERH paper proves, and we see no way to extract it; Hypothesis~\ref{hyp:density} is modelled on that shape. The requirement in Hypothesis~\ref{hyp:amp} that $T$ be nonzero with \ref{H1} and \ref{H2} holding for a common normalisation is, in either form, the nonvanishing statement $e(T)\ge c_0A$ of Theorem~5.6; in their comparison with Bombieri's proof (Table~2) it ``plays the role of nonvanishing on the curve''.
	
	\subsection*{Why, according to \cite{OAI2026ERH}, determinants cannot supply it}
	The introduction of \cite{OAI2026ERH} addresses this directly. Section~2.1 shows that the Vandermonde determinant gives multiplicity one per unit of degree at every prime, hence Mertens's bound and no more, and that raising to the $m$-th power multiplies both sides of the product formula by $m$. Section~1.3 (``Creating multiplicity'') explains that multiplicity must come from Frobenius at the auxiliary prime $q$, through $b^m\equiv b\pmod q$ for a digit $b$ and $m$ a power of $q$, while nonvanishing must come from an \emph{increase in rank} when exact values replace residues. Section~2.4 (``Why place the indices in the plane'') then shows that for a matrix the two are incompatible: if the two summands $w,z$ of $y=w+z$ label a single column index, a linear map at that point appends $y$ for free and no rank increase is left; if they are placed at distinct points, no map can form the sum, and the increase survives, but one is no longer in the world of matrices. The co-location principle of Remark~\ref{rem:colocation} is the same phenomenon seen from the other side: the Frobenius substitution at the counted primes needs the variables together, while the rank increase at $q$ needs them apart. The tension is resolved there with $\abs S\ge3$ and the direct-sum additivity of the spectral functionals. This argument is consistent with the analysis of \cref{sec:flattening}, and it indicates that no determinant construction of this kind can give either hypothesis, whatever the exponent; we have not made this indication into a theorem.
	
	\subsection*{The exponent does not help}
	The multiplicity exponent $\frac12-\delta$ enters \cite{OAI2026ERH} in exactly two places: the budget $m^{2+50\xi}=o(X)$, equivalently $(2+50\xi)(\frac12-\delta)<1$ (p.~36), which is needed because testing at frequency $1/m$ costs a factor of order $m$ for each of the $m$ factors; and the requirement $p\ge X/m^{5\xi}$ in the tag test. Both are constraints on $m$ from \emph{above}, and a smaller $\eta$ only loosens them. Parts~IV--VI of the source do not contain the symbol $X$ at all: every parameter there is $m$, $\xi$, $N=\floor{m^{1+2\xi}}$ or $A=\floor{\sqrt{\log m}}$. The construction is therefore the same for $\eta=\frac1{12}$ and for $\eta=\frac12-\delta$, and we see no indication that a weak amplification is easier to construct than the full one. The remark after \cref{thm:intro-main} must be read accordingly: any $\eta>0$ would suffice for the quasi-Riemann hypothesis, but the geometric work required is the same for every $\eta$.
	
	\subsection*{What a self-contained proof would need}
	A proof of the quasi-Riemann hypothesis along the lines of Part~III consists of \cref{thm:density} and Lemma~\ref{lem:bridge} (three pages, proved here) together with Hypothesis~\ref{hyp:density}, which is not proved here. Its natural candidate source is Parts~II--VI of \cite{OAI2026ERH} (about $120$ pages), resting on the adelic comparison theorem \cite[Theorem~A.1]{OAI2026Adelic} and \cite[Theorem~A.3]{OAI2026Sim}, the planar spectral functionals of \cite[Theorem~1.1]{OAI2026Euc} and their existence proof \cite[Parts~II--III]{OAI2026Euc}, and the Gaussian cut formula and scored exterior powers of \cite[Appendices~A--B]{OAI2026ATG}. If that source does supply it, the three pages replace their Part~I for Dirichlet characters, and nothing else is replaced. We do not claim that Hypothesis~\ref{hyp:density} can be established by anything shorter than the argument that proves the extended Riemann hypothesis in \cite{OAI2026ERH}, nor that it follows from that argument as written; in particular, this paper does not give, and does not claim a route to, an unconditional proof of the quasi-Riemann hypothesis that is independent of, or shorter than, \cite{OAI2026ERH,OAIQRH}. We include the density route nonetheless because its form is the one suggested by the construction of \cite{OAI2026ERH} as we read it, and we hope that isolating it as a single explicit statement will be useful to readers who know that construction better than we do: either to confirm that it supplies Hypothesis~\ref{hyp:density}, or to identify the precise point at which it does not.

	\section{Concluding remarks}\label{sec:conclusion}
	
	The adelic ledger \cref{eq:ledger-general} is the only arithmetic output of the comparison theorems that this paper uses, and its content is governed by one parameter, the multiplicity $m$ with which the counted primes are read against the archimedean height. At $m=1$ the ledger is realised unconditionally by determinants: the Vandermonde tensor at the split primes and the Galois-graph jet tensor at the inert primes, with the two variables of the latter co-located so that the twisted Frobenius substitution is a restriction. Their ledgers give the two-sided inequality \cref{eq:two-sided}, uniform in the conductor, and from it the exclusion of Landau--Siegel zeros with the explicit constant of \cref{eq:exclusion}, as in \cite{Kominers2026}. Proposition~\ref{prop:jensen} shows that nothing in the flattening layer beyond the product formula for a determinant contributes to this, and \cref{sec:flattening} shows that no choice of parameters localises the jet ledger to a multiplicative window: the determinant constructions of Part~II have amplification exponent zero.
	
	At $m=X^\eta$ the ledger would give a fixed zero-free half-plane. \Cref{thm:reduction,thm:density} show that a half-plane of nonvanishing for all Dirichlet $L$-functions modulo $q$ follows from one-sided upper bounds on the prime mass of windows of logarithmic length $\log q_0$ in the residue classes, either at every scale (\cref{thm:reduction}, by Landau's theorem) or at a positive proportion of scales with Gaussian weights (\cref{thm:density}, by the explicit formula). \Cref{thm:ledger,thm:ledger-density} translate these bounds into the ledger: a nonzero tensor whose local losses at the counted primes are a fixed fraction of its archimedean cost, with the amplification coming from a power of $q_0$ in the exponent. The natural candidate source of such tensors is the geometric construction of \cite{OAI2026ERH}, on which Hypothesis~\ref{hyp:density} is modelled; whether it delivers the hypothesis is not established here. Part~III is therefore a clarification of the analytic bookkeeping: it reduces the quasi-Riemann hypothesis, and indeed the half-plane $\re s>1-\eta$ for any $\eta$, to a single property of a single tensor, and the conclusion depends on the construction through the exponent $\eta$ alone.
	
	The two halves of the paper thus meet at the multiplicity parameter. What separates the unconditional result from the conditional one is not the analysis, which is short in both cases, nor, as far as we can see, the exponent, but the passage from $\abs S=2$ to $\abs S\ge3$: from determinants, whose ledgers are product formulas, to placed tensors whose spectral functionals are additive on direct sums and whose comparison laws average over simultaneous restrictions. A direct construction of an amplified tensor within the planar theory, independent of the full apparatus of \cite{OAI2026ERH}, remains the central open problem of this approach.
	
	\vspace{1cm}
	
	\noindent
	\textbf{Acknowledgement.} 
	The project, its scope and framework are due to the author. An initial draft was prepared by Gemini from the author's prompt, which included \cite{OAI2026ATG}. Several of the arguments in the present version were developed in vibemathing sessions with Claude  and Gemini. The author has checked all the arguments by hand and takes full responsibility for the contents of this paper, and heartily thanks the moderators at Hexagon for their input, which improved the exposition and scope of the paper.


\begin{thebibliography}{99}
		\small
		
		\bibitem{Barreto2026}
		K.~Barreto,
		\emph{An elementary proof of the non-existence of Landau--Siegel zeros},
		manuscript, 3 pp., 19 October 2026.
		
		\bibitem{CVZ2023}
		M.~Christandl, P.~Vrana, and J.~Zuiddam,
		\emph{Universal points in the asymptotic spectrum of tensors},
		J.\ Amer.\ Math.\ Soc.\ \textbf{36} (2023), no.~1, 31--79.
		
		\bibitem{Davenport}
		H.~Davenport,
		\emph{Multiplicative Number Theory}, 3rd ed., revised by H.~L.~Montgomery,
		Graduate Texts in Mathematics, vol.~74, Springer-Verlag, New York, 2000.
		
		\bibitem{Dwork1962}
		B.~Dwork,
		\emph{On the zeta function of a hypersurface},
		Inst.\ Hautes \'Etudes Sci.\ Publ.\ Math.\ \textbf{12} (1962), 5--68.
		
		\bibitem{Eto2026ERH}
		T.~Eto,
		\emph{Reading OpenAI's proof of the extended Riemann hypothesis: an introduction to arithmetic tensor geometry},
		Hexagon preprint \texttt{hexagon:2612.01637v1}, December 2026.
		
		\bibitem{Eto2026abc}
		T.~Eto,
		\emph{Reading OpenAI's proof of the $abc$ conjecture: arithmetic tensor geometry and the interplay of addition and multiplication},
		Hexagon preprint \texttt{hexagon:2612.01760v1}, December 2026.
		
		\bibitem{green2026siegel}
		B.~Green,
		\emph{On Landau--Siegel zeros},
		Hexagon Math preprint \texttt{hexagon:2610.00311v2}, October 2026.
		
		\bibitem{mawia2026siegel}
		R.~Mawia,
		\emph{An algebraic formulation of the exclusion of Landau--Siegel zeros},
		Hexagon Math preprint \texttt{hexagon:2612.00522v1}, December 2026,
		\url{https://hexagonmath.org/2612.00522v1}.
		
		\bibitem{MawiaRelative}
		R.~Mawia,
		\emph{On the exclusion of Landau--Siegel zeros for $L$-functions of quadratic Hecke characters},
		Hexagon preprint \texttt{hexagon:2612.02310v2}, 2026,
		\url{https://hexagonmath.org/2612.02310v2}.
		
		\bibitem{Kominers2026}
		S.~D. Kominers,
		\emph{Small algebraic integers and Frobenius prime sums},
		Harvard Business School Working Paper 27-052, 2026.
		
		\bibitem{Nelson2026notes}
		P.~Nelson,
		\emph{Some notes on recent results on Landau--Siegel zeros},
		October 2026, \url{https://ultronozm.github.io/math/20261020T163023--siegel-zeros.html}.
		
		\bibitem{Nelson2026workbook}
		P.~Nelson,
		\emph{GRH workbook}, \S14.2,
		November 2026, \url{https://ultronozm.github.io/grh-workbook/20261125T008000--one-cm-determinant__workbook.html}.
		
		\bibitem{MontVauI}
		H.~L. Montgomery and R.~C. Vaughan, \emph{Multiplicative number theory. I. Classical theory}, Cambridge Studies in Advanced Mathematics, vol.~97, Cambridge University Press, Cambridge, 2007.
		
		\bibitem{OAI2026Euc}
		OpenAI,
		\emph{Euclidean geometry in the asymptotic spectrum of tensors},
		OpenAI Math Release preprint, November 24, 2026, 86 pp.,
		\url{https://github.com/openai/math/tree/main/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026}.
		
		\bibitem{OAI2026ATG}
		OpenAI,
		\emph{Arithmetic tensor geometry},
		OpenAI Math Release preprint, December 11, 2026,
		\url{https://github.com/openai/math}.
		
		\bibitem{OAI2026Adelic}
		OpenAI,
		\emph{Adelic comparison for tensors and Hodge filtrations},
		OpenAI Math Release preprint, December 11, 2026,
		\url{https://github.com/openai/math}.
		
		\bibitem{OAI2026abc}
		OpenAI,
		\emph{The $abc$ conjecture},
		OpenAI Math Release preprint, December 11, 2026,
		\url{https://github.com/openai/math}.
		
		\bibitem{OAI2026ERH}
		OpenAI,
		\emph{The extended Riemann hypothesis for Dedekind zeta functions},
		OpenAI Math Release preprint, December 11, 2026, 145 pp.,
		\url{https://github.com/openai/math/tree/main/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026}.
		
		\bibitem{OAI2026Sim}
		OpenAI,
		\emph{Simultaneous adelic comparison and arithmetic tensor geometry},
		OpenAI Math Release preprint, December 14, 2026,
		\url{https://github.com/openai/math}.
		
		\bibitem{OAIQRH}
		OpenAI,
		\emph{The quasi-Riemann hypothesis},
		OpenAI Math Release preprint, October 5, 2026,
		\url{https://github.com/openai/math/tree/main/preprints/The-Quasi-Riemann-Hypothesis-October-5-2026}.
		
		\bibitem{OAIQRHlong}
		OpenAI,
		\emph{The quasi-Riemann hypothesis: a zero-free half-plane $\re s>7/8$},
		OpenAI Math Release preprint, September 30, 2026,
		\url{https://github.com/openai/math/tree/main/preprints/The-Quasi-Riemann-Hypothesis-September-30-2026}.
		
		\bibitem{openai2026siegel}
		OpenAI,
		\emph{Uniform exclusion of Landau--Siegel zeros},
		OpenAI Math Release preprint, October 2026,
		\url{https://github.com/openai/math}.
		
		\bibitem{Strassen1988}
		V.~Strassen,
		\emph{The asymptotic spectrum of tensors},
		J.\ Reine Angew.\ Math.\ \textbf{384} (1988), 102--152.
		
	\end{thebibliography}
\end{document}